\documentclass[11pt,reqno]{amsart}
\usepackage{iftex}
\iftutex
  \usepackage{lmodern}
  \usepackage{unicode-math}
\else
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
  \usepackage{amssymb}
  \input{glyphtounicode}\pdfgentounicode=1
  \pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=-1
\fi
\usepackage{array,booktabs,url}
\usepackage{microtype}
\usepackage[hidelinks,unicode]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}
\numberwithin{equation}{section}

\newcommand{\F}{\mathbb F}

\makeatletter
\def\@textbottom{\vskip\z@\@plus.5\linespacing}

\def\section{\@startsection{section}{1}%
  \z@{1.5\linespacing\@plus.5\linespacing}{.75\linespacing}%
  {\normalfont\scshape\centering}}
\def\subsection{\@startsection{subsection}{2}%
  \z@{\linespacing\@plus.5\linespacing}{-.5em}%
  {\normalfont\bfseries}}
\def\thm@space@setup{%
  \thm@preskip=.7\baselineskip\@plus.2\baselineskip\@minus.2\baselineskip
  \thm@postskip=\thm@preskip}

\newcommand{\proofstep}[1]{\par
  \addvspace{.5\linespacing\@plus.7\linespacing}%
  \noindent{\normalfont\bfseries #1.}\hskip5\p@\@plus\p@\@minus\p@
  \ignorespaces}

\AtBeginDocument{\let\house@label\label \def\label#1#{\house@labeli{#1}}}
\def\house@labeli#1#2{\house@label#1{#2}\ifvmode\nobreak\fi}

\let\house@makecol\@makecol
\def\@makecol{\ifvoid\footins\else
  \dimen@\dp\@cclv \setbox\@cclv\vbox{\unvbox\@cclv\kern-\dimen@}\fi
  \house@makecol}

\let\house@mmeasure\mmeasure@
\def\mmeasure@#1{\house@mmeasure{#1}\global\dt@ptrue}

\AtBeginDocument{\let\glb@currsize\relax}

\def\@cite#1#2{{\@citestyle[\citeform{#1}\if@tempswa,~#2\fi]}}

\def\@settitle{\begin{center}\baselineskip14\p@\relax
  \bfseries\@title\end{center}}
\let\house@maketitle\maketitle
\def\maketitle{\edef\shorttitle{\expandafter\expandafter\expandafter
  \unexpanded\expandafter\expandafter\expandafter{\shorttitle}}%
  \house@maketitle}
\makeatother

\allowdisplaybreaks

\newcommand{\PaperTitle}{Sharp Entropy Bounds for Polynomial Sumset Extractors}
\newcommand{\ShortPaperTitle}{Polynomial sumset extractors}

\newcommand{\PaperAuthor}{Benedek Blackthorn}
\newcommand{\PaperEmpty}{}
\newcommand{\PaperDOI}{10.5281/zenodo.25338279}
\newcommand{\PaperORCID}{0009-0004-3906-2919}
\newcommand{\ReleaseVersion}{1.0.0}
\newcommand{\PaperAuthorNote}{Independent researcher.
  ORCID \href{https://orcid.org/\PaperORCID}{\PaperORCID}.
  Version \ReleaseVersion.
  \ifx\PaperDOI\PaperEmpty\else DOI \href{https://doi.org/\PaperDOI}{\PaperDOI}.\fi}
\newcommand{\PaperDate}{December 17, 2026}
\newcommand{\PaperKeywords}{sumset extractors, random polynomials, randomness extraction, read-once linear branching programs}

\newcommand{\displayabs}[1]{\left|#1\right|}
\ifPDFTeX
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{radicalBig}{221A}
  \pdfglyphtounicode{braceleftbig}{007B}
  \pdfglyphtounicode{bracerightbig}{007D}
  \pdfglyphtounicode{parenleftBigg}{0028}
  \pdfglyphtounicode{parenrightBigg}{0029}
  \pdfglyphtounicode{floorleftBigg}{230A}
  \pdfglyphtounicode{floorrightBigg}{230B}
  \pdfglyphtounicode{braceleftBigg}{007B}
  \pdfglyphtounicode{bracerightBigg}{007D}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{producttext}{220F}
  \pdfglyphtounicode{productdisplay}{220F}
  \newcommand{\copyglyph}[1]{\pdfliteral direct{/Span << /ActualText <FEFF#1> >> BDC}}
  \newcommand{\closeglyph}{\pdfliteral direct{EMC}}
  \renewcommand{\displayabs}[1]{\mathinner{%
    \copyglyph{007C}\left|\closeglyph #1\copyglyph{007C}\right|\closeglyph}}
  \let\printednotin\notin
  \renewcommand{\notin}{\mathrel{\copyglyph{2209}\printednotin\closeglyph}}
  \let\printedne\ne
  \renewcommand{\ne}{\mathrel{\copyglyph{2260}\printedne\closeglyph}}
\fi
\newcommand{\abs}[1]{\lvert\,#1\,\rvert}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},pdfsubject={Version \ReleaseVersion, DOI \PaperDOI},pdfkeywords={\PaperKeywords},pdflang={en}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\V}[1]{\F_2^{#1}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\cP}{\mathcal P}
\newcommand{\tv}{\operatorname{TV}}
\title[\ShortPaperTitle]{\PaperTitle}
\author{\PaperAuthor}
\thanks{\PaperAuthorNote}
\ifx\PaperDate\PaperEmpty\date{}\else\date{\PaperDate}\fi
\begin{document}
\begin{abstract}
Fix $D\ge3$ and $0<\varepsilon<1/2$. With high probability
a uniform binary polynomial $f$ of degree at most $D$ extracts
a bit with error at most $\varepsilon$ from the sum of any two
independent $n$-bit sources of min-entropy at least
$k\ge C_{D,\varepsilon}n^{1/(D-1)}$, even given either summand.
This threshold is sharp up to constants. For $D\ge4$, interpolation
on grids of sums allows a correction table $H(x,y)$ of binary rank up to
$c_{D,\varepsilon}\min\{k^D/n,k^{\lfloor D/2\rfloor}\}$ chosen after
$f$. For cubics, approximate duality gives weighted bias
$2^{-\Omega(k^2/n)}$ at $k\ge C\sqrt n$ for rank at most $k$.
The probability that $f$ is constant on some sumset of affine
dimension at least $r$ with summands of size at least $2^k$ is
$2^{-\Theta_D(rk^{D-1})}$ for $k\le r\le n$ and $k^{D-1}\ge C_D n$.

For an explicit cubic, take any coordinate of $x\mapsto x^7$ on
$\F_{2^n}$. At every fixed entropy rate above $1/2$ it has
exponentially small bias under corrections of rank at most $n$.
For rank at most $k$ its error is below $1/10$ at $k\ge n/2+12$,
even given either summand.

For $D\ge4$, the typical log size saving below $n$ for read-once
linear branching programs approximating $f$ with error $\varepsilon$
on uniform inputs has order $n^{1/(D-1)}$ in the strong model
and $n^{1/(D-2)}$ in the weak model.
\end{abstract}
\maketitle

\section{Two sets and a polynomial}\label{sec:intro}
Let $X$ and $Y$ be independent random vectors in $\V n$.
Suppose that every atom of either law has mass at most $2^{-k}$,
so that each source has min-entropy at least $k$.
How large must $k$ be before a polynomial $f$ of degree at most
$D$ can make $f(X+Y)$ nearly uniform for \emph{every} such pair?

First ask only for dispersion, meaning that $f(X+Y)$ takes both values.
Cohen and Tal~\cite[Theorem~B.1]{ct} show that every such
polynomial is constant on some affine space $v+U$ of dimension
$\Omega_D(n^{1/(D-1)})$. Take $X,Y$ uniform on $v+U,U$ respectively.
Alrabiah, Goodman, Mosheiff and Ribeiro~\cite[Theorem~2 and
Section~6, conference version]{agmr} prove extraction by random polynomials at
entropy $O_{D,\varepsilon}(n^{1/\lfloor D/2\rfloor})$ for fixed
error $\varepsilon$ and $D\ge4$. Their bound gives no nontrivial
threshold for cubics. They ask how far the gap can be closed
even for dispersion. For every fixed $D\ge3$ we reach the
obstruction up to constant factors for extraction. For quartics
the sufficient entropy drops from order $\sqrt n$ to order $\sqrt[3]n$.

Write $D=d+1$ with $d\ge2$. We use multilinear representatives
over $\F_2$. A random polynomial in $\cP_D(n)$ has independent fair
coefficients on all squarefree monomials of degree at most $D$,
including the constant. All logarithms are binary. A nonempty set
has entropy equal to the logarithm of its size and affine dimension
equal to the dimension of the span of its differences.
Dimensions, lengths, entropy thresholds and error exponents $b,t,q$
are nonnegative integers. Positive constants $c,C$ may change
from line to line. Unless specified, they and the thresholds
for large parameters depend only on $D$. When a probability
tends to one, the required lower bound on $n$ may also depend
on the fixed error.

For a phase $H:\V n\times\V n\to\F_2$ write
\[
 \beta_k(H)=\sup_{X,Y,u,v}
    \abs{\E\,u(X)v(Y)(-1)^{H(X,Y)}},
\]
where $X,Y$ are independent with min-entropy at least $k$, and
$u,v$ are complex weights of modulus at most one. For $0\le k\le n$
the supremum is attained. The two capped probability simplices
and the products of closed unit disks are nonempty and compact,
and the objective is continuous. This quantity bounds
the ordinary bias and twice the total variation
distance of $(X,H(X,Y))$ from $(X,U_1)$, with $U_m$ an independent
uniform $m$-bit word. Take $v=1$ and let $u$ choose the sign of
the conditional bias given $X$. The same holds with $Y$ revealed.

\begin{theorem}\label{thm:grid}
There is an absolute constant $C>0$ with the following property.
Let $4\le J\le D$, $1\le k\le n$ and $b,w,\sigma\ge1$ be integers.
Put $\rho=2\sigma k$ and suppose
\[
 CJw\le k,\qquad 2^{6b}\sigma n\le w^{J-1},\qquad
 2^{2b}\sigma\le w^{\lfloor(J-2)/2\rfloor},\qquad
 2^{2b}t\le w^J .
\]
Fix any $g:\V n\times\V n\to\F_2$. Except with probability at
most $2^{-t}$, a uniform $f\in\cP_D(n)$ satisfies
\[
  \beta_k\big(f(x+y)+g(x,y)+L(x,y)+A(x)\cdot B(y)\big)\le2^{-b}
\]
for every bilinear form $L$ and all maps $A,B:\V n\to\V\rho$.
In particular, on every rectangle with at least $2^k$ rows and
$2^k$ columns, $f(x+y)+g(x,y)$ agrees with $L(x,y)+A(x)\cdot B(y)$
on at most a fraction $1/2+2^{-b-1}$ of the entries.

For $m$ independent samples $F=(f_1,\ldots,f_m)$ and a fixed
$m$-bit mask $g$, replace $t$ by $m+t$ in the hypotheses.
Except with probability at most $2^{-t}$, every nonzero parity
of $F(x+y)+g(x,y)$ satisfies both bounds with arbitrary
$L,A,B$. On this event put
\[
 Z=F(X+Y)+g(X,Y)+H(X,Y)+L(X,Y)+r(X)+s(Y).
\]
Here $L$ is any $m$-tuple of bilinear forms, $r,s$ are arbitrary,
and each nonzero parity of $H$ is a table of binary rank at
most $\rho$. For all these choices and all such pairs of sources,
\[
 \max\{\tv((X,Z),(X,U_m)),\tv((Y,Z),(Y,U_m))\}
                  \le (2^m-1)2^{-b-1}.
\]
\end{theorem}

With the numerical parameters fixed, only the mask $g$ must be
chosen before the sample. The term $A(x)\cdot B(y)$
allows any binary matrix of rank at most $\rho$, by rank factorization.
The factors for different parities of $H$ need not agree.
The joint error bound sums the contributions of the $2^m-1$
nonzero parities by Fourier inversion.

For a useful choice of parameters, let $4\le J\le D$, $1\le k\le n$
and $b\ge1$. Put $w=\lfloor k/(CJ)\rfloor$ and
$j=\lfloor(J-2)/2\rfloor$. If $w^{J-1}\ge 2^{6b}n$, take
\[
 \sigma=\min\left\{
  \left\lfloor\frac{w^{J-1}}{2^{6b}n}\right\rfloor,
  \left\lfloor\frac{w^j}{2^{2b}}\right\rfloor\right\},
 \qquad t=\left\lfloor\frac{w^J}{2^{2b}}\right\rfloor .
\]
Then $\sigma\ge1$ and $t\ge n$. Indeed $w\le n$, so
$w^{J-2}\ge2^{6b}$ and $3j\ge J-2$. The weighted and
rectangle bounds hold simultaneously at all ranks up to
$2\sigma k$ except with probability at most $2^{-t}$.
Pad shorter factorizations with zeros.

For fixed $D\ge4$ take $J=D$. At rank $2k$ this gives
weighted bias $O_D((n/k^{D-1})^{1/6})$ with high probability
for each fixed mask. Take the largest admissible $b$ or
use the bound one if none exists. For cubics with $g=0$,
rank $k$ and arbitrary bilinear corrections allow bias
$2^{-\Omega(k^2/n)}$ when $k\ge C\sqrt n$
(Corollary~\ref{cor:extract}). At higher entropy
Alrabiah et al.\ can give smaller error.

On unperturbed quartic sums their bound is $O(\sqrt n/k)$,
smaller than our $O(n^{1/6}/\sqrt k)$ when $k/n^{2/3}\to\infty$.

\emph{Can we choose the polynomial explicitly?}
Take a coordinate of the seventh power in $\F_{2^n}$.
With rank allowance $k$, Theorem~\ref{thm:collision} gives
error below $1/10$ at $k\ge n/2+12$, even given either input.
For even $n$ this bit vanishes on all sums from a subspace of
dimension $n/2$ (Proposition~\ref{prop:half}).
At any fixed rate above one half, take $\ell=\lfloor n/2\rfloor+3$
in Theorem~\ref{thm:seventh}. Then $2\ell>n$ and $k-\ell$
grows linearly with $n$, so even at rank $n$ the bias is
exponentially small. Corollary~\ref{cor:seventh} gives several bits.
Reaching the $\sqrt n$ threshold explicitly with a cubic
remains open.

\emph{How much rank can we allow?}
Fix $D\ge4$ and $b\ge1$. For $k\ge C_{D,b}n^{1/(D-1)}$ we get
\[
  2\sigma k\asymp_{D,b}\min\{k^D/n,k^{\lfloor D/2\rfloor}\}.
\]
Thus on every such rectangle one must change at least a fraction
$1/2-2^{-b-1}$ of the entries to obtain rank at most $2\sigma k$.
A factorization on the rectangle extends by zero to the full table.

For $g=0$ the second scale is optimal up to a constant factor.
On a common $k$-space the table $f(x+y)$ has binary rank at most
$2\sum_{i=0}^{\lfloor D/2\rfloor}\binom{k}{i}$ by the
Croot--Lev--Pach decomposition~\cite[proof~of~Lemma~1]{clp},
in the form of Dvir and Edelman~\cite[Lemma~2.1]{de}.
A correction of rank at most this bound cancels the table there.
Thus the rank order is sharp already for
$k\ge C_{D,b}n^{1/\lceil D/2\rceil}$. For quartics this occurs
at the square root, while extraction starts at the cube root.

Where do we gain? Alrabiah et al.~\cite[full~version,
Definition~14 and Lemmas~\mbox{14--15}]{agmr} project both sets onto
short labels and take one representative per label. On the grid
of sums, the polynomial values are independent. With $T$ points
per side, concentration gives an exponent of order $T^2$ at
fixed error, while listing the points costs $2nT$ bits.
Their $T$ has order $k^{\lfloor D/2\rfloor}$ for fixed $D$.

Their equation~(14) compares the two marginals while the
choices are independent. Equation~(15) controls the pair
when one random invertible matrix supplies both labels.
Thus a uniform cell averaged over the grids has joint law
within $2^{-\Omega(k)}$ of the product law in total variation.
A test with values in $[-1,1]$, including any corrected sign,
changes its mean by at most twice that distance.
For fixed $b$ and large $k$ the distance
is at most $2^{-b-2}$, so a mean above $2^{-b}$ gives some
grid with mean above $2^{-b-1}$ by averaging.
On any $T$ by $T$ grid two rank factors and separate signs
take $2\rho T+2T$ bits, and a bilinear form takes at most
$n^2$. In particular, if $T\ge 2^{2b+8}(n+\rho+1)$, then
\[
 2nT+2\rho T+2T+n^2\le 2^{-2b-6}T^2
\]
by $n^2\le nT$. Thus even the one-point count has room for
rank of order $T$ when $T$ is a sufficiently large multiple
of $n$. For even $D$ this is the scale of the sharp rank
comparison above. For odd $D$ the sharp range starts earlier,
when $k^{\lceil D/2\rceil}$ is of order $n$.

We take many points per label. For quartics two factors read
the two labels from the sum. Within a label pair we choose the
points in the two groups to be jointly linearly independent.
One linear form can then
select a row and vanish on the entire column group. A second
form does the reverse. Their product reads a single cell from
the sum. In the spread case with both spans of
dimension $O(k)$, order $k$ labels with order $k$ points each
give order $k^4$ cells
at a cost of $O(nk+k^3)$ bits for the spans and the lists.
For bounded $\sigma$ the rank factors also cost just $O(k^3)$ bits.
This is where the cube root enters. The proof of
Theorem~\ref{thm:grid} in Section~\ref{sec:cubic} allows the
two list lengths to differ and handles concentration on smaller spaces.

\emph{Growing degree.}
For $D\ge4$ and large $n$ we can stop at degree
$J=\nobreak\min\{D,\lfloor(\log n)/10\rfloor\}$. Set $\sigma=1$ and
$w=\nobreak\lceil(2^{6b}n)^{1/(J-1)}\rceil$ in Theorem~\ref{thm:grid}.
For fixed $b$, entropy of order $J n^{1/(J-1)}$ suffices.
For $D=J$ the unmasked problem already requires this order
by Cohen and Tal~\cite[Theorem~1]{ct}.
For larger $D$ the threshold has order $\log n$. The lower bound
holds even without a degree restriction. As Cohen and Tal observe
after their theorem, every Boolean function is constant on an affine
space of dimension $\Omega(\log n)$.
Alrabiah~et~al.~\cite[conference~version,~p.~38:8]{agmr}
already obtain logarithmic entropy at logarithmic degree.
For $4\le D=o(\log n)$ their fixed-error bound
$O(Dn^{1/\lfloor D/2\rfloor})$ and our $O(Dn^{1/(D-1)})$
have different orders.

\subsection*{The cost of a monochromatic sumset}
For the remaining estimates we fix $D$. Adding a few points
to a large source can raise its affine dimension without much
effect on the bias.
For exact constancy, each new direction has a cost.

Call $(A,B)$ a \emph{$(k,r)$-pair} if $A,B\subseteq\V n$,
$|A|,|B|\ge2^k$ and the affine dimension of $A+B$ is at least $r$.
For base points $x_0\in A$, $y_0\in B$, the direction space of
$A+B$ is the sum of the spans of $A-x_0$ and $B-y_0$.
Indeed the differences from $x_0+y_0$ lie in that sum and include
both generating sets. Every pair meeting the size condition is a
$(k,k)$-pair, since $A+B$ contains a translate of $A$.

A table $T:\V n\times\V n\to\F_2$ \emph{splits} on the pair
if there are a bilinear form $L$ on $\V n$ and functions
$u,v:\V n\to\F_2$ such that
\[
            T(x,y)=L(x,y)+u(x)+v(y)\qquad(x\in A,\ y\in B).
\]
The form $L$ may be chosen after seeing the table. We say $T$
\emph{splits at level $k$} if it splits on some $(k,k)$-pair.
Write $M_{k,r}$ for the event that $f$ is constant on $A+B$
for some $(k,r)$-pair.

\begin{theorem}\label{thm:sum}
Let $1\le k\le r\le n$ and let $f$ be uniform in $\cP_D(n)$.
If $k^d\ge Cn$, then for every fixed $g:\V n\times\V n\to\F_2$,
\[
 \Prob\{ f(x+y)+g(x,y)\text{ splits on some }(k,r)\text{-pair}\}
                        \le 2^{-\lfloor c r k^d\rfloor}.
\]
Throughout the full range $1\le k\le r\le n$ we have
$\Prob(M_{k,r})\ge 2^{-C r k^d}$.
In particular, at $r=k$ the splitting bound for $k^d\ge Cn$
is $2^{-\lfloor c k^D\rfloor}$ and the monochromatic lower bound
is $2^{-C k^D}$ for all $k$ in the stated range.

If $k^d\ge Cn$, then conditional on $M_{k,k}$, with probability
at least $1-2^{-\lfloor c k^D\rfloor}$ every monochromatic sumset
with both summands of size at least $2^k$ has affine dimension
at most $Ck$.
\end{theorem}

For fixed even $D\ge4$ and $k\ge C_D n^{2/D}$, the upper
bound $2^{-\Omega_D(k^D)}$ on $\Prob(M_{k,k})$ already follows
from Alrabiah et al.~\cite[full~version, Theorem~6]{agmr}.
Theorem~\ref{thm:sum} reaches $k\ge C_D n^{1/(D-1)}$ for every
degree under consideration and measures the cost of each further
dimension. A single example accounts for both factors in the exponent.
Let $A$ be the first coordinate $k$-space, and enlarge it to $B$
by adding just $e_{k+1},\ldots,e_r$. The sum spans $r$ dimensions,
but each extra direction adds only a translate of $A$. On this
translate the difference from the original polynomial has degree
at most $d$. The same example limits the number of output bits.

\begin{corollary}\label{cor:parity}
Let $1\le k\le r\le n$, $k^d\ge Cn$, and take $m$ independent
uniform polynomials $f_i\in\cP_D(n)$. Put $F=(f_1,\ldots,f_m)$.
For any fixed $g:\V n\times\V n\to\V m$, with probability at least
$1-2^{m-\lfloor c r k^d\rfloor}$ no nonzero parity of $F(x+y)+g(x,y)$
splits on a $(k,r)$-pair. For $g=0$ and any $0\le k\le r\le n$,
this property requires
\[
             m\le\sum_{j=3}^D\binom{k}{j}
                         +(r-k)\sum_{j=2}^{d}\binom{k}{j}.
\]
In particular, at level $k$ the failure probability is at most
$2^{m-\lfloor c k^D\rfloor}$ in the stated range, and the unmasked
ceiling becomes $m\le\sum_{j=3}^D\binom{k}{j}$.
\end{corollary}

Section~\ref{sec:gradient} proves Theorem~\ref{thm:sum} and
Corollary~\ref{cor:parity} using a gradient estimate.
The parity conclusion concerns linear relations. It allows many
more outputs than could be close to uniform on a source of
entropy $k$.

How much can a program save by sharing partial computations?
For strongly read-once linear branching programs the splitting
bound forces log size at least $n-O_d(n^{1/d})$ for a typical
polynomial (Theorem~\ref{thm:linear}). For read-once programs that query
individual bits we determine the saving to within a constant.
Even if the next query depends on previous answers, the minimum
log size is $n-(d!\,n)^{1/d}+O_d(1)$ with high probability
(Theorem~\ref{thm:coordinate}). The proof counts coincidences
between the functions left after partial assignments.
Allowing a fixed error reveals two different scales for
linear queries (Theorem~\ref{thm:approx}).

Why should arbitrary sets behave at all like a subspace?
Suppose a table splits. Fix a base point in one summand and
compare enough other points with it to obtain independent
directions. This prescribes polynomial differences on the entire
other summand. The directions cost few bits to record. We shall
see that the probability of so many agreements is smaller still.

The difficulty is already visible in a single monomial. The
coefficient of $x_1x_2x_3$ occurs in three different derivatives,
so we cannot sample the three derivative functions independently.
At any one point the gradient is uniform for $D\ge1$.
Condition on every coefficient except those of the linear
terms, which translate the gradient by a uniform vector. We count the possible relations among its
values at many points at once.
If the first coordinate rows allow many choices for a relation,
a positive fraction of the later rows must satisfy extra equations.
That tradeoff gives the probability bound.

Sections~\ref{sec:gradient}--\ref{sec:relations} develop this
argument. The grid proof at the start of Section~\ref{sec:cubic}
is independent and can be read first. We then treat cubics
and turn to exact computation and approximation in
Sections~\ref{sec:programs} and~\ref{sec:approx}.

\section{A prescribed gradient}\label{sec:gradient}

For $P\in\cP_D(a)$ let $\nabla P$ denote the formal gradient of
its multilinear representative. In the $i$th coordinate this gives
$P(x+e_i)+P(x)$. These $a$ derivatives have many coefficients in
common. The next estimate holds for every choice of the values
we ask them to take.

\begin{theorem}\label{thm:hits}
Let $1\le k\le a$, $k^d\ge Ca$, and fix any map $R:\V a\to\V a$.
For a uniform $P\in\cP_D(a)$,
\[
      \Prob\bigl\{|\{x:\nabla P(x)=R(x)\}|\ge2^k\bigr\}
                      \le 2^{-\lfloor c a k^d\rfloor}.
\]
For the zero prescription, the probability of at least $2^k$ hits
is at least $2^{-C a k^d}$ for every $1\le k\le a$.
Here and below $c,C>0$ may depend on $D$.
\end{theorem}

The upper bound gives the sumset and graph estimates below.
Sections~\ref{sec:lists} and~\ref{sec:relations} prove it. The
lower bound follows from the example for Corollary~\ref{cor:section}.

\begin{proof}[Proof of Theorem~\ref{thm:sum} from Theorem~\ref{thm:hits}]
Suppose the table splits on a $(k,r)$-pair. Transpose the table
and exchange $A,B$ if needed so that $B$ has the larger affine
dimension, say $a$. Then
\[
                     k\le a\le n,\qquad r\le 2a.
\]
Enlarge the affine span of $A$ to an $a$-flat $x_0+U$. Choose
$y_0,\ldots,y_a\in B$ so that $w_i=y_i+y_0$ for $1\le i\le a$
are independent. Taking differences gives
\[
 f(x+y_i)+f(x+y_0)+g(x,y_i)+g(x,y_0)
       = L(x,w_i)+v(y_i)+v(y_0)\qquad(x\in A).
\]
Record the right sides only on $x_0+U$. These are $a$ affine
functions of $a$ variables and cost $a(a+1)$ bits together.

There is a linear map $\pi:\V n\to\V a$ that is an isomorphism
on $U$ and sends $w_i$ to $e_i$. Indeed, prescribe it on
$W=\Span\{w_1,\ldots,w_a\}$, extend the restriction on $U\cap W$
to an isomorphism on $U$, and extend from $U+W$ to the whole space.

Fix the recorded data and one such $\pi$ before sampling.
Take independent uniform $f_0\in\cP_D(n)$ and $P\in\cP_D(a)$.
Then $f_0+P\circ\pi$ has the law of $f$, since $P\circ\pi$ has
degree at most $D$ after multilinear reduction and adding it
permutes the choices of $f_0$. Now condition on $f_0$.
Writing $z=\pi(x+y_0)$, the two terms from $P$ in the $i$th
difference are $P(z+e_i)+P(z)$. As $x$ runs over $x_0+U$,
$z$ runs once through $\V a$. The equations therefore prescribe
$\nabla P$ by a single map $R$ on $\V a$. We need at least $2^k$
hits, without specifying which points give them.

For a given $a$, the orientation, flat, $y_i$ and affine functions
cost $O(an)$ bits.
For $k^d\ge Cn$ with $C$ sufficiently large, Theorem~\ref{thm:hits}
and a geometric sum give an upper bound of
\[
   \sum_{\substack{k\le a\le n\\2a\ge r}}
         2^{O(an)-\lfloor c a k^d\rfloor}
            \le 2^{-\Omega_D(r k^d)} .
\]

For the lower bound take the coordinate example in
Section~\ref{sec:intro}. Write $U$ for the first $k$-space.
On $U$ and its translates $U+e_i$ for $k<i\le r$ the only
monomials that can survive are those supported on the first $k$
coordinates and those with one additional index in $(k,r]$.
Setting all their coefficients to zero costs
\begin{equation}\label{eq:flatcost}
       \sum_{j=0}^D\binom{k}{j}+(r-k)\sum_{j=0}^d\binom{k}{j}
                         \le (D+1)r k^d
\end{equation}
bits. This proves the lower bound, including when $k^d<Cn$.

Finally, conditional on $M_{k,k}$ the probability of a
monochromatic example of dimension greater than $Hk$ is
$\Prob(M_{k,Hk+1})/\Prob(M_{k,k})$ for any positive integer $H$
with $Hk<n$. Take $g=0$ in the upper bound and use
\eqref{eq:flatcost} at $r=k$ in the denominator. This gives
\[
               2^{(D+1)k^D-\lfloor c(Hk+1)k^d\rfloor}
\]
as an upper bound. Choosing $H$ so that $cH\ge D+2$ gives
the conclusion, since the event is empty when $Hk\ge n$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:parity}]
Each nonzero parity of the tuple is uniform in $\cP_D(n)$.
Apply Theorem~\ref{thm:sum} to its fixed mask and sum over the
$2^m-1$ parities.

For the converse, retain from \eqref{eq:flatcost} just the
monomials of total degree at least three. If $m$ exceeds their
number, a nonzero parity cancels all their coefficients. On the
coordinate example the resulting polynomial agrees with a
quadratic. Substituting $x+y$ in a quadratic gives a bilinear
form plus separate functions of $x$ and $y$, hence a splitting.
This argument also works for $k=0$.
\end{proof}

Corollary~\ref{cor:section} gives a geometric version of
the prescribed-gradient estimate.
Here one has to take care with changes of coordinates. For example,
the square of a linear form has zero formal derivative in
characteristic two, but its multilinear representative is the
form itself.

\begin{corollary}\label{cor:section}
Let $1\le k\le r\le n$ and let $f$ be uniform in $\cP_D(n)$.
Consider the event that an affine $n$-flat in $\V n\times\V n$
whose input projection has dimension at least $r$ contains at
least $2^k$ points of the graph of $\nabla f$.
Its probability is at most $2^{-\lfloor c r k^d\rfloor}$ if
$k^d\ge Cn$, and at least $2^{-C r k^d}$ throughout the full range.
In particular the upper bound for unrestricted $n$-flats is
$2^{-\lfloor c k^D\rfloor}$ when $k^d\ge Cn$.
\end{corollary}

\begin{proof}
Project the flat onto the input coordinates. Write its image
as $x_0+U$ with $\dim U=a\ge r$ and its vertical direction
as $W^\perp$. Then $\dim W=a$. For a basis $w_1,\ldots,w_a$
of $W$, membership of $(x,\nabla f(x))$ in the flat prescribes
$w_i\cdot\nabla f(x)$ as affine functions of $x\in x_0+U$.
Indeed the output modulo $W^\perp$ is an affine function of
the input.

Choose a maximal set $I$ of coordinates whose restrictions are
independent on both $U$ and $W$. Extend them to coordinate bases
of $U^*$ and $W^*$ by adjoining $J$ and $K$, respectively.
By maximality, each coordinate in $J$ restricts to the span of
$I$ on $W$, and likewise each in $K$ to the span of $I$ on $U$.
In particular $J,K$ are disjoint. Pair their elements arbitrarily.
Let $\pi$ keep the coordinates in $I$ and take the sum of the
two coordinates of each pair. Modulo the coordinates in $I$,
the paired rows give the $J$ coordinates on $U$ and the $K$
coordinates on $W$. Thus $\pi$ is an isomorphism on both
spaces and its rows have disjoint supports.

Choose the basis of $W$ with $\pi w_i=e_i$. Each coordinate
step changes $\pi x$ by at most one coordinate step. Thus
\[
     w_i\cdot\nabla(P\circ\pi)(x)
          =(\pi w_i)\cdot\nabla P(\pi x)
          =(\nabla P(\pi x))_i .
\]
Adding $P\circ\pi$ to $f_0$ again gives a prescribed gradient
on $\V a$. The two spaces, the translate and the affine functions
cost $O(an)$ bits. Applying Theorem~\ref{thm:hits} and summing
over $a\ge r$ proves the upper bound.
An unrestricted flat containing $2^k$ graph points automatically
projects onto a flat of dimension at least $k$.

For the lower bound use the same vanishing conditions as in
\eqref{eq:flatcost}. On the first $k$-space all the first $r$
derivatives vanish, since both $x$ and $x+e_i$ belong to the
sumset for $i\le r$. Take the product of the first $r$-space
in the input and the last $(n-r)$-space in the output. This
$n$-flat contains the required graph points. Taking $r=n=a$
also proves the lower bound in Theorem~\ref{thm:hits}.
\end{proof}

\section{Lists of independent evaluations}\label{sec:lists}

If $2^k$ points meet a prescription, how many lists can we draw
from them on which the prescription is expensive to satisfy?
We will use about $a k^{d-1}$ points. A large subset confined
to a small linear space needs a separate argument, given in
Lemma~\ref{lem:concentrated}. Outside that case we can arrange
independence even after discarding most of the coordinates.

For $x\in\V a$ let $v_j(x)$ be the vector of squarefree monomials
of degree at most $j$, including the constant. Write $H_j(T)$ for
the dimension of the span of $v_j(T)$. Call $S\subseteq\V a$
\emph{spread} at level $k$ if every subset of at least
$2^{\lfloor k/2\rfloor}$ points spans a linear space of dimension
greater than $a/4$.

Wei's generalized Reed--Muller weights~\cite[Theorem~7]{wei}
and the inclusion matrix bound of Keevash and
Sudakov~\cite[Theorem~1.5]{ks} give the stronger first bound $\sum_{i=0}^j\binom hi$.
We use balanced cuts in the rank recurrence of~\cite[pp.~719--720]{ks}
to obtain the second bound and the block estimate that follows.

\begin{lemma}\label{lem:rank}
For $j\ge1$ and $|T|\ge2^h$ with $h\ge1$ one has $H_j(T)\gg_j h^j$.
For sufficiently large $k$ and any $a\ge k$, if $S$ is spread at
level $k$ and $T\subseteq S$ has at least $2^{k-2}$ points, then
$H_d(T)\gg_d a k^{d-1}$.
\end{lemma}

\begin{proof}
For a hyperplane $H$ we have
\[
       H_j(T)\ge H_j(T\cap H)+H_{j-1}(T\setminus H).
\]
Indeed $H_j(T)$ is the dimension of the space of restrictions of
degree at most $j$. The kernel of further restriction to $T\cap H$
contains the functions of degree at most $j-1$ on the other side
multiplied by the affine form cutting out $H$.

We can cut any set of size at least four with at least a quarter
on each side. More generally, this works for a distribution whose
largest atom has mass at most $1/4$. Take two independent samples.
A random linear form gives them the same value with probability
at most $1/4+\nobreak(3/4)/2=\nobreak5/8$. Thus some form splits the mass in
proportions $\theta,1-\theta$ with $\theta^2+(1-\theta)^2\le\nobreak5/8$.

Make $u$ such cuts, each time continuing on the zero side. This
gives $u$ terms at degree $j-1$, one for each discarded side.
Repeat on those terms. After $j$ rounds we have $u^j$ nonempty
sets of rank one at degree zero, provided $|T|4^{-ju}\ge4$.
Take $u=\lfloor h/(4j)\rfloor$ and use $H_j(T)\ge1$ for bounded $h$.
For the second estimate use $d-1$ rounds and
$u=\lfloor k/(5d)\rfloor$. Each final set has at least
$2^{\lfloor k/2\rfloor}$ points, so its linear coordinates alone
give rank greater than $a/4$.
\end{proof}

We also need products whose derivatives are easy to control.

Put $p=d-2$. A block consists of a list of linear forms.
Different blocks use disjoint sets of coordinates.
Let $F(x)$ list the products obtained by choosing either one form
or the constant one from each of $p$ blocks. When $p=0$ set $F(x)=(1)$.

\begin{lemma}\label{lem:blocks}
Suppose $|S|=2^k$, $k\le a\le k^d$ and $k$ is sufficiently large.
There are $S_0\subseteq S$ with $|S_0|\ge2^{k-1}$ and $p$ blocks
of equal length using at most $a/300$ coordinates and at most $k/100$
forms in total such that
\[
   \dim\Span F(T)\gg_d k^p\qquad
   (T\subseteq S_0,\ |T|\ge 2^{k-\lfloor k/L\rfloor})
\]
for an integer $L\ge1$ depending only on $d$.
\end{lemma}

\begin{proof}
For $p=0$ take $S_0=S$. Otherwise choose disjoint groups of
coordinates so that even after keeping only the coordinates in
one group, no word has too many companions with the same pattern.

To find the groups, expose a uniform $X\in S$ in coordinate order.
For $x\in S$ put
\[
   w_i(x)=-\log\Prob\{X_i=x_i\mid X_{<i}=x_{<i}\}.
\]
The weights sum to $k$. Apart from a fraction at most $2/a^2$ of
the words, each weight is at most $3\log a$. Indeed at each step
the chance of taking a bit of conditional probability below $a^{-3}$
is at most $2a^{-3}$.

Independently for each coordinate, assign it to group $j$
with probability $\alpha=1/(1000p)$ for each $1\le j\le p$,
leaving it unassigned with probability $1-p\alpha$.
For each word satisfying the bound, the weight in a given group
has mean $\alpha k$ and variance at most $3\alpha k\log a$.
Since $\log a\le d\log k$, the expected fraction of words for which
any group has weight below $\alpha k/2$ is $o(1)$. The probability
of using more than $a/300$ coordinates is at most $3/10$.
Fix groups within this budget and retain a set $S_0$ of at least
half the words meeting every weight requirement.

For a prescribed pattern on one group, the number of retained
words with this pattern is at most $2^{k-\alpha k/2}$. To see this,
factor the mass $2^{-k}$ of each word into conditional probabilities.
The factors in the group have product at most $2^{-\alpha k/2}$.
The products of the remaining factors sum to at most one over
these words. They are the probabilities in the experiment that
forces the prescribed bits and samples all others by the original
conditional laws, stopping if a prefix becomes impossible.

In each group choose $h=\lfloor\alpha k/8\rfloor$ linear forms.
For independent uniform words in $S_0$, the probability that
the block values agree, averaged over these forms, is at most
\[
                          2^{1-\alpha k/2}+2^{-h}.
\]
The first term bounds agreement on the entire group, and for
different patterns each random form gives a fair comparison.
Fix a block attaining this bound in each group. Since the square
of any atom is at most the collision probability, each block value
occurs on at most $2^{(1-\epsilon)k}$ retained words for some
$\epsilon>0$ depending only on $d$.

Now take $1/L<\epsilon/4$ and $u=\lfloor\epsilon k/(8p)\rfloor$.
Along any branch of $pu$ quarter cuts on $T$, each part has
size at least $|T|4^{-pu}\ge2^{(1-\epsilon/2)k}$. Hence every
block value has relative frequency at most $2^{-\epsilon k/2}
\le1/4$. Use the cuts of Lemma~\ref{lem:rank}, in each round
cutting by an affine combination of one block. On a discarded side
we can multiply products from the remaining blocks by that combination.
Thus the same argument gives rank at least $u^p$.
\end{proof}

For integers $a,k,q$ with $1\le q$, put $\ell=aq$ and $m=\lfloor a/100\rfloor$.
Think of a list of $\ell$ points as the columns of a matrix.
Choose $m$ distinct coordinates in any order as the initial rows
and write $X_\nu\in\V m$ for their entries in column $\nu$.
Call the initial rows \emph{admissible} if
\begin{enumerate}
\item the $\ell$ vectors $v_d(X_\nu)$ are linearly independent, and
\item there are $p$ blocks of equal length on these rows, with
at most $k/100$ forms in total, such that every set $I$ of positions
satisfies
\[
     ks\le400q\ \Longrightarrow\ |I|\le2s,\qquad
     s=\dim\Span\{F(X_\nu):\nu\in I\}.
\]
\end{enumerate}

\begin{lemma}\label{lem:selection}
For a constant $M>0$ depending only on $d$, let $k\le a\le k^d$,
$1\le q\le k^{d-1}/M$ and $k$ be sufficiently large.
If $S\subseteq\V a$ has size $2^k$ and is spread at level $k$,
then at least $2^{\lfloor k\ell/2\rfloor}$ ordered lists in $S$
are admissible for some choice of initial rows, which may depend
on the list.
\end{lemma}

\begin{proof}
First draw a longer list of $N=c_d\ell$ points from $S_0$ in
Lemma~\ref{lem:blocks}, with $c_d$ a fixed integer to be chosen.
At each step choose uniformly among points whose full $v_d$
extends the independent list already drawn. There are at least
$B=2^{k-2}$ choices. Otherwise at least $B$ points would have rank
less than $N$, contrary to Lemma~\ref{lem:rank} once $M$ is large
compared with $c_d$.

Put $R=2^{k-\lfloor k/L\rfloor}$. By increasing $M$ we ensure
that a space of dimension $s\le400q/k$ contains the products
$F(x)$ of fewer than $R$ points of $S_0$, since
$400q/k\le(400/M)k^p$. If the second admissibility condition
fails, some $2s$ positions have product rank at most $s$ for
such an $s\ge1$. The constant product rules out rank zero.
At least $s$ of those positions must lie in the span of their
predecessors among the $2s$. At each designated position require
also that the preceding rank is at most $s$. The conditional
probability of meeting both requirements is at most $R/B$,
regardless of all earlier draws. The chance of any failure
is therefore at most
\[
                   \sum_{s\ge1}(4N^2 R/B)^s=o(1),
\]
since $N$ is polynomially bounded in $k$.

For cubics, $d=2$ and $F(x)=(1)$. Every nonempty set
of positions has $s=1$, while $M>400$ gives $400q<k$.
The second admissibility condition is then automatic.

To restrict the coordinates, partition them into $300d$ parts
of sizes at most $\lceil a/(300d)\rceil$. Choose $N$ independent
monomial rows on the full list. Each is supported on a union of
at most $d$ parts. Since there are at most $c_d=(300d+1)^d$ such unions, one of
them supports $\ell$ independent rows. Including the block
coordinates still uses at most
$a/300+d+a/300\le m$ coordinates for large $k$. Pad to $m$ and
choose $\ell$ columns independent on the selected monomial rows.
The second condition passes to this sublist.

There are at least $B^N/2$ successful lists, as each has probability
at most $B^{-N}$. A given ordered sublist in the original coordinates
has at most $2^N 2^{k(N-\ell)}$ completions. Division gives at least
$2^{k\ell-3N-1}$ admissible lists, as required.
\end{proof}

Write $\partial_z v_j(x)$ for the formal directional derivative,
whose entry for a monomial on $J$ is
$\sum_{i\in J}z_i\prod_{j\in J\setminus\{i\}}x_j$.

\begin{lemma}\label{lem:cost}
Let $k$ be sufficiently large, $a\ge k$ and $q\ge1$. Let the initial
rows be admissible. For any space $W$ of dimension at most $4q$
in the space of $v_{d-1}$, the number of choices of
$Z_1,\ldots,Z_\ell\in\V m$ satisfying
$\partial_{Z_\nu}v_{d-1}(X_\nu)\in W$ for every $\nu$
is at most $2^{\lfloor k\ell/20\rfloor}$.
\end{lemma}

\begin{proof}
Let $K$ be the common kernel of the block forms. A fixed linear
map $M$ satisfies
\[
           M\partial_z v_{d-1}(x)=F(x)\otimes z\qquad(z\in K).
\]
Indeed, for a product $Q$ of forms from distinct blocks consider
$x_i Q(x)$ before multilinear reduction. Its derivative along
$z\in K$ is $z_i Q(x)$. At most one chosen form involves $x_i$.
If one does, write it as $x_i+\psi$ with $\psi$ independent of
$x_i$, and write $Q'$ for the product of the other forms. Then
\[
           x_iQ=x_i(x_i+\psi)Q'=x_i^2Q'+x_i\psi Q'.
\]
The first term has derivative zero along $z$, since
$\partial_z x_i^2=0$ and the factors of $Q'$ kill $z$.
Delete this term. The remaining polynomial is squarefree by
disjointness of the blocks and has the required derivative.
Replacing $x_i^2$ by $x_i$ could change the derivative.

Write $h_\nu$ for the dimension of the allowed directions in
column $\nu$. Mark the columns with $h_\nu>k/50$. In each marked
column the intersection with $K$ still has dimension at least
$k/100$. Tensoring that intersection with $F(X_\nu)$ gives a
subspace of $MW$. For independent product vectors the corresponding
subspaces form a direct sum. Thus the rank on the marked columns
is at most $400q/k$, so at most $800q/k$ columns are marked.
In particular, for cubics with $400q<k$ there are none.
The logarithm of the number of choices is
\[
             \sum_\nu h_\nu
                  \le k\ell/50+800mq/k\le k\ell/20
\]
for large $k$.
\end{proof}

\section{Counting gradient relations}\label{sec:relations}

For two lists $X,Z$ of $\ell$ points in $\V a$, call $Z$ a
\emph{relation} at $X$ if
\[
               \sum_{\nu=1}^\ell
               \partial_{Z_\nu}v_{d+1}(X_\nu)=0 .
\]
Here the columns denote full vectors, with restrictions indicated
when needed.

\begin{lemma}\label{lem:moment}
For any $X$, any $R:\V a\to\V a$ and a uniform $P\in\cP_D(a)$,
the probability that $\nabla P(X_\nu)=R(X_\nu)$ for all $\nu$
is at most $2^{-a\ell}$ times the number of relations at $X$.
\end{lemma}

\begin{proof}
The kernel of the transpose of the map from coefficients to the
$a\ell$ gradient entries consists exactly of the relations. If
the map has rank $\rho$, a nonempty fibre has relative size
$2^{-\rho}$ and there are $2^{a\ell-\rho}$ relations.
\end{proof}

There are $2^{a\ell}$ lists before imposing any condition, and
every list has the zero relation. In the range of
Lemma~\ref{lem:selection}, a spread set of $2^k$ hits supplies
at least $2^{\lfloor k\ell/2\rfloor}$ admissible lists. This
leaves room for an extra factor of $2^{k\ell/4}$ in the count of pairs of a list and a relation.

\begin{lemma}\label{lem:count}
Suppose $k\le a\le k^d$, $1\le q\le k^{d-1}$ and $k$ is sufficiently
large. Put $\ell=aq$. For a fixed ordered choice of the initial coordinate indices,
the number of pairs
$X,Z$ with $X$ admissible on these rows and $Z$ a relation at $X$
is at most
\[
                   2^{a\ell+\lfloor k\ell/4\rfloor}.
\]
\end{lemma}

\begin{proof}
Read the two matrices together, row by row, using the dual numbers
$\F_2[\varepsilon]/(\varepsilon^2)$. A row is a pair $r=(x,z)$ of
binary vectors of length $\ell$, representing $x+\varepsilon z$.
Write
\[
      (x,z)(u,v)=(xu,xv+zu),\qquad
      [(x,z),(u,v)]=x\cdot v+z\cdot u ,
\]
with coordinatewise products. The bracket sums the second component
of the product. Thus a relation requires each row to be orthogonal
to every product of at most $d$ distinct other rows, including
the empty product.

\proofstep{The cost of the initial rows}
For this proof write $X_\nu,Z_\nu$ for the initial segments and set
\[
                U_\nu=v_{d-1}(X_\nu),\qquad
                V_\nu=\partial_{Z_\nu}v_{d-1}(X_\nu).
\]
Choose $W$ of dimension at most $4q$ minimizing the number $E$
of exceptions to
\[
                         V_\nu\in W\cup(U_\nu+W).
\]
The translate will arise when we multiply a later row by a product
of initial rows. For fixed $E$ the initial rows cost at most
\[
                       m\ell+mE+k\ell/20+O(\ell)
\]
bits. First give all $X_\nu$, the exceptional positions and
their $Z_\nu$. At every other position record a bit choosing
$V_\nu$ or $V_\nu+U_\nu$ in $W$. Shrink $W$ to the span of these
chosen vectors. A subset of positions specifying a basis and the
directions at them cost at most $\ell+4qm$ bits.
Once these directions are fixed, two completions of the
unrecorded columns differ by directions whose derivative vectors
all lie in this fixed $W$. Lemma~\ref{lem:cost} bounds their
number by $2^{\lfloor k\ell/20\rfloor}$.

\proofstep{Why later rows save bits}
Start with the span $P$ of products of at most $d$ distinct
initial rows. Its first projection is all of $\V\ell$ by
admissibility. Each new row $r$ must lie in $P^\perp$.
Then enlarge $P$ by products of $r$ with at most $d-1$ distinct
initial rows. All subsequent rows are still orthogonal to $P$.
The first entry of a row in $P^\perp$ determines its second,
since $(0,z)\in P^\perp$ forces $z=0$. Thus any step costs at
most $\ell$ bits.

Write $b(\lambda)=(u,v)$ for the combination with coefficients
$\lambda$ of the products of at most $d-1$ distinct initial rows.
For a possible next row $r$ put
\[
                  K_r=\{\lambda:r b(\lambda)\in P\}.
\]
The codimension of $K_r$ is the increase in $\dim P$ at this step.
The increases sum to at most $\ell$, since the dimension starts
at least $\ell$ and never exceeds $2\ell$. At most $a/4$ rows
can therefore have increase greater than $4q$.

For a row with increase at most $4q$ take $W_r=K_r^\perp$ in the
ordinary coefficient space. Let $E'\ge E$ be the number of
exceptions for this $W_r$. At each such position the linear forms
\[
               u_\nu=\lambda\cdot U_\nu,\qquad
               v_\nu=\lambda\cdot V_\nu
\]
on $K_r$ satisfy $v_\nu\ne0$ and $v_\nu\ne u_\nu$ as forms.
Thus for uniform $\lambda\in K_r$ the pair is $(0,1)$ with
probability at least $1/4$. Among the $E'$ exceptions the expected
number of these pairs is at least $E'/4$, and the number never
exceeds $E'$. Consequently at least an eighth of $K_r$ gives
at least $E'/8$ pairs, also when $E'=0$.

Now fix $\lambda$ and let $I$ consist of \emph{all} positions
with pair $(0,1)$. Rows using this coefficient vector lie in
\[
           R_\lambda=\{s\in P^\perp:s b(\lambda)\in P\}.
\]
For $s=(x,z)$ and $t=(x',z')$ in $R_\lambda$, we have
$s b(\lambda)\in P$ and $t\in P^\perp$, so
\[
  0=[s b(\lambda),t]=
  \sum_\nu \bigl(u_\nu(x_\nu z'_\nu+z_\nu x'_\nu)+v_\nu x_\nu x'_\nu\bigr).
\]
Restrict to the subspace where the first entries are supported
on $I$. Outside $I$ both $x_\nu$ and $x'_\nu$ vanish, and on $I$
only $x_\nu x'_\nu$ remains. Thus the first entries on $I$ span
a space contained in its own orthogonal complement,
so its dimension is at most $|I|/2$. Since first projection is
injective and the support restriction costs at most $\ell-|I|$
dimensions,
\[
                    \dim R_\lambda\le\ell-|I|/2 .
\]
Count pairs $(r,\lambda)$ with $\lambda\in K_r$ and $|I|\ge E/8$.
Each row of increase at most $4q$ occurs for a fraction at least
$2^{-4q}/8$ of \emph{all} coefficient vectors. Each coefficient
vector admits at most $2^{\ell-E/16}$ such rows. This bounds the
number of choices at a small increase by $2^{\ell-E/16+4q+3}$,
even though $K_r$ depends on the row.

Use one bit per row to specify which estimate applies. At least
$a-m-a/4$ rows save $E/16$ bits each before overheads, more than
enough to pay $mE$. Since $aq=\ell$, the total including the
choice of $E$ is at most $a\ell+k\ell/20+O(\ell)$ bits. This
gives the stated bound for large $k$.
\end{proof}

It remains to treat the sets of hits for which the selection
argument is unavailable. Here a small span gives many independent
derivative tests directly.

\begin{lemma}\label{lem:concentrated}
Under the hypotheses of Theorem~\ref{thm:hits}, the probability
that at least $2^{\lfloor k/2\rfloor}$ hits lie in one linear
space of dimension at most $a/4$ is at most
$2^{-\lfloor c a k^d\rfloor}$, for suitable $c,C$ depending only on $d$.
\end{lemma}

\begin{proof}
Fix such a space of dimension $p$ and complete a basis of it by
$a-p$ standard coordinate vectors. Write the polynomial in these
coordinates. It remains uniform in $\cP_D(a)$ because the linear
change and its inverse preserve the degree bound. On the space,
the differences along the chosen standard vectors are independent
uniform polynomials of degree at most $d$ in $p$ variables. Each
uses exactly the coefficients containing its own extra variable
and no other extra variable. These differences are entries of
the prescribed gradient in the original coordinates.

By Lemma~\ref{lem:rank} the hits include $j=\lfloor c' k^d\rfloor$
points with independent degree-$d$ evaluations, for a sufficiently
small fixed $c'>0$. Each fixed list gives all prescribed differences
with probability $2^{-(a-p)j}$. Counting spaces, bases and lists
costs at most $O(a^2)+pj$ bits. As $p\le a/4$, the probability
is at most $2^{O(a^2)-aj/2}$. The hypothesis $k^d\ge Ca$ absorbs
the first term.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:hits}]
Take $q=\lfloor k^{d-1}/M\rfloor$ with $M$ from
Lemma~\ref{lem:selection}, enlarged to at least one. We may ensure
$k$ is sufficiently large by taking $C$ large, since $a\ge k$.
Outside the event of Lemma~\ref{lem:concentrated}, any $2^k$ hits
form a spread set. They supply at least $2^{\lfloor k\ell/2\rfloor}$
admissible lists. For each fixed choice of initial rows,
Lemmas~\ref{lem:moment} and~\ref{lem:count} give an expected number
of admissible hit lists at most $2^{\lfloor k\ell/4\rfloor}$.
There are at most $a^m$ choices of rows in order. Markov's
inequality therefore bounds the remaining probability by
\[
           a^m 2^{1-k\ell/4}=2^{-\Omega_d(a k^d)},
\]
since $a\le k^d$ and $\ell=aq$. Adding the two bounds and
decreasing $c$ proves the theorem.
\end{proof}

\section{Extraction on sums}\label{sec:cubic}
\subsection*{Interpolation on grids of sums}
We first treat sets with real signs.

\begin{proof}[Proof of Theorem~\ref{thm:grid}]
Put $p=J-2$, $e=b+5$ and $\eta=2^{-e}$. We first prove that
every table
\[
 T(x,y)=(-1)^{f(x+y)+g(x,y)+L(x,y)+A(x)\cdot B(y)+r(x)+s(y)}
\]
with arbitrary row and column signs has mean at most $8\eta$
on every product of two sets of size at least $2^k$.
We may also transpose the table.

\proofstep{Counting the grids}
Take two lists of lengths $R,S\ge1$ whose linear spans have
dimensions $a,c$. As in~\cite[full~version, Definition~14]{agmr},
call the grid independent if polynomials of
degree at most $D$ can prescribe arbitrary values on its $RS$
indexed sums. For the random $f$ these values are independent
fair bits, by surjectivity of a linear map. The number of bits
needed to specify the lists and all corrections on them is at most
\[
 N=n(a+c)+ac+(a+\rho+1)R+(c+\rho+1)S.
\]
Record bases for the two spans and the matrix of $L$ in these
bases. For each point record its coordinates, a $\rho$-bit word
and a sign. The mask $g$ is fixed.

For $\ell\le M$ independent fair signs $\xi_i$,
\[
 \Prob\{\lvert Z\rvert>\eta M\}\le 2\exp(-\eta^2 M/2)
 \qquad\text{where}\quad Z=\sum_{i=1}^\ell\xi_i
\]
by $\E\exp(\eta\xi_i)=\cosh\eta\le\exp(\eta^2/2)$.
An independent grid has $R,S\le2^n$, so there are at most
$2^{8n}$ choices of the four sizes $a,c,R,S$. A union bound
shows that except with probability $2^{-t}$ or less, every
independent grid satisfying
\begin{equation}\label{eq:cells}
                  16(N+8n+t+1)\le \eta^2 RS
\end{equation}
has mean at most $\eta$. Fix such an $f$. The cost and the
independence condition are invariant under transposition.

\proofstep{Finding an independent grid}
Say a set is spread up to $u$ with loss $\ell$ if every
linear space of dimension at most $u$ contains less than
a $2^{-\ell}$ fraction of it. Suppose $X,Y$ are spread up
to $u,v$ respectively with the same loss. Choose
$i+j=p$, a width $\lambda\ge1$ and group sizes $r_0,s_0\ge1$ with
\begin{equation}\label{eq:fibers}
 r_0\le u,\quad r_0+s_0\le v,\quad
 (\lambda^i+1)2^{2p\lambda+2e+12}\le2^\ell.
\end{equation}
If the mean on $X\times Y$ exceeds $4\eta$, we claim there
is an independent grid of mean above $\eta$ with
$R=r_0\lambda^i$ rows and $S=s_0\lambda^j$ columns.

Map both sets by the same linear projection $\pi$ to $p$
blocks of $\lambda$ bits. We can make every fiber have relative size
$(1\pm\eta/8)/M$ in each set, where $M=2^{p\lambda}$. Indeed, if
$\mu$ is the projected law of a uniform point of $X$, then
for a random linear map
\[
 \E_\pi\sum_z(\mu(z)-1/M)^2\le1/|X|<2^{-\ell}
\]
by counting collisions and applying spread to singletons.
For some $\pi$ the sum of the two squared errors is at most
$2^{1-\ell}$. Thus every individual error is at most
$2^{(1-\ell)/2}\le\eta/(8M)$ by~\eqref{eq:fibers}.

Use $\lambda^i$ labels on the first side, one unit vector in
each of the first $i$ blocks and zeros elsewhere, translated
by a common word $\alpha$. On the second side use the last
$j$ blocks and a translation $\gamma$. An empty group of
blocks gives just one label. In each selected fiber take one
group of points. Each row group concatenated with each column group
must be linearly independent.

To see that this suffices, subtract $\alpha+\gamma$ from
the label of a sum. A product of one coordinate in each block
selects any desired pair of groups. Within that pair take a linear form that is
one on the desired row point and zero on all other points of
both groups. Its value on the sum $x+y$ selects exactly that row.
A second linear form selects the column in the same way.
The product of all $p+2$ factors is the indicator of a single
cell on the grid. This proves independence.

Score each point of $X$ by its mean against $Y$. Averaging
over $\alpha$ makes the mean of the selected fiber scores
equal to the unweighted mean over all fibers, within $\eta/8$
of the initial score. Choose $\alpha$ attaining at least
this average. Take $r_0$ points in each fiber in turn, avoiding
the span of the preceding points in that group. Now fix these
rows, score $Y$ against their list and choose $\gamma$ in
the same way. At each of the $s_0$ choices per column group,
avoid the union of the spans formed by adjoining each row
group in turn to the preceding points of this column group. The forbidden fraction of a fiber
at either step is at most
$2M(\lambda^i+1)2^{-\ell}\le\eta/8$ by spread.
Removing a fraction $\delta$ lowers the mean by at most $2\delta$,
since the original mean is a mixture of two scores in $[-1,1]$.
We can thus choose a point with score at least the fiber mean
minus $\eta/4$. The two steps
lose less than $2\eta$ in all, proving the claim.

\proofstep{The choice of scale}
If the first set lies in a small space, we can use more
labels on that side and specify more rows cheaply.
The columns must pay for describing each row, and the rows for
each column. The total area must also pay for both bases and the
failure exponent in~\eqref{eq:cells}. At the same time the
entropy loss from passing to smaller spaces must fit in the
gap between successive scales. Put $W=2^{30}w$, $H=2^{2p}$ and
\[
 u_z=\lfloor k/4\rfloor H^z,\qquad K_z=k-\lfloor k/2^{z+2}\rfloor.
\]
Stop at the first $z$ with $u_{z+1}\ge n$. At each level
through this one put
\[
 q=2^z,\quad u=u_z,\quad\lambda=2^{64}\lfloor W/q\rfloor,\quad
 \ell=16(p+2)\lambda,\quad P=4n\,2^e.
\]
For a sufficiently large absolute $C$ in the theorem we have
\begin{align}
 P\le2^\ell,\quad K_z+4\ell\le K_{z+1},\qquad
 u\lambda^p&\ge 2^{60p}\eta^{-6}\sigma n,\notag\\
 u\lambda^{\lfloor p/2\rfloor}&\ge 2^{13}\eta^{-2}\rho,\qquad
 u^2\lambda^p\ge 2^{60p}\eta^{-2}t.\label{eq:width}
\end{align}
Indeed $Wq^{2p}\le u\le n\le W^{p+1}$ gives $q^2\le W$
and hence $W\le2q\lfloor W/q\rfloor\le2\lfloor W/q\rfloor^2\le2^\lambda$.
Now $2^{6e}\sigma n\le W^{p+1}$ gives $P\le2^\ell$ and $e\le4p\lambda$.
In particular the last condition of~\eqref{eq:fibers} holds
for every $i\le p$. The gap $K_{z+1}-K_z$ is at least
$\lfloor k/(8q)\rfloor$, enough for $4\ell$ since $k\ge CJw$.
Since $q^2\lambda\ge2^{63}W$,
$u\lambda^p\ge2^{63p}W^{p+1}$. This also gives the area bound
as $u\ge W$ and $2^{2e}t\le W^{p+2}$.
For $j=\lfloor p/2\rfloor\ge1$ the shorter list has enough
room for the rank factors because
\[
 u\lambda^j\ge(k/8)(q^2\lambda)^j
       \ge(k/8)2^{63j}W^j\ge 2^{13}\eta^{-2}\rho ,
\]
using $2^{2e}\sigma\le W^j$.

Write $a_*=\min(n,Hu)$, $h=2^{10}\eta^{-2}$,
$v=\min(n,4hH\sigma u)$ and $r_0=\lfloor u/4\rfloor$.
Suppose $X$ spans at most $a_*$ dimensions and is spread
up to $u$. Two cases suffice for the grid argument.
\begin{enumerate}
\item If $Y$ spans at most $v$ dimensions and is spread
up to $u$, take $i=\lceil p/2\rceil$, $j=\lfloor p/2\rfloor$
and $s_0=r_0$.
\item If $v<n$ and $Y$ is spread up to $v$, take
$i=p$, $j=0$ and $s_0=\lfloor v/2\rfloor$.
\end{enumerate}
In the first case use $u$ for both cutoffs in~\eqref{eq:fibers}.
In the second case the column list has rank at most $S\le v$
even if $Y$ spans the whole space. Thus in both cases
$a\le a_*$ and $c\le v$.

Here is the cost calculation. By~\eqref{eq:width},
$u\lambda^p\ge(8hH)^3\sigma n$. In the first case
\[
 R^2\ge u^2\lambda^p/64\ge h^2v^2,\qquad
 \lambda^{3j}\ge \lambda^p\ge(8hH)^3,
\]
using $v^2\le4hH\sigma un$ and $u\le n$. Thus $R\ge hv$,
$S\ge h a_*$ and $R\ge S\ge u\lambda^j/8\ge h\rho$.
In the second case $R\ge u\lambda^p/8\ge hn$ and
$S\ge h\max(a_*,\rho)$ since $v=4hH\sigma u$ and
$\rho\le16\sigma u\le H\sigma u$.
In both cases $RS\ge u^2\lambda^p/64\ge h\max(nv,t)$.
The two list terms of $N$ cost at most $3RS/h$ each. The
basis and bilinear terms cost at most $3nv$. Together with
$8n+t+1$ the total is at most $19RS/h$, giving~\eqref{eq:cells}.
Consequently the mean is at most $4\eta$ in either case.

\proofstep{Descent}
We prove by induction on $z$ that if both sets have entropy
at least $K_z$ and the first spans at most $u_z$ dimensions,
their mean is at most $5\eta+2z/P$, in either orientation.
The base case is empty since $K_0>u_0$. If the assertion fails at $z+1$, put
$\tau=5\eta+(2z+1)/P$. Among subrectangles
choose one maximizing the sum of $T-\tau$. Each side retains
at least a $1/P$ fraction, since the original excess was at
least the original area divided by $P$. Restricting either
side alone to any nonempty subset leaves mean at least $\tau$,
by deleting that subset in the maximizing rectangle.

Call the retained sets $X,Y$. If $X$ is not spread up to
$u_z$, restrict it to a witnessing space and apply the
induction hypothesis. Otherwise, if $v<n$ and $Y$ is spread
up to $v$, the second grid case applies. Failing this, keep
at least a $2^{-\ell}$ fraction of $Y$ in a space of dimension
at most $v$, taking all of $Y$ if $v=n$. If this subset is
spread up to $u_z$, apply the first grid case. Otherwise
restrict it once more to a witnessing space and apply induction
with the sides exchanged. Each side has lost at most $3\ell$
bits. All restrictions after maximization were on a single
side in each branch, so the mean is still at least $\tau$,
a contradiction throughout.

The last index used for the induction is at most $n$,
giving the promised $8\eta$ bound. For real weights in
$[-1,1]$ we may take signs by linearity. For either source
with the other fixed, the largest mean under the atom bound
is attained by placing equal mass on the $2^k$ best points.
An overall sign change handles absolute values. Splitting
both complex weights into real and imaginary parts costs
a factor of four, and $32\eta=2^{-b}$. For uniform points on a
rectangle and $u=v=1$ the signed mean is twice the
agreement fraction minus one.

Return to $m$ output bits. Each nonzero parity of the tuple is
uniform in $\cP_D(n)$.
Apply the one-bit estimate with exponent $m+t$ and take a
union bound. The joint distance follows by the Fourier
calculation in the proof of Corollary~\ref{cor:strong} below,
with the fixed parity mask and a rank factorization of the
corresponding parity of $H$ included in the phase.
\end{proof}

\subsection*{Small error for cubics}

In a mixed monomial of total degree at most three, at least one
side occurs linearly. Grouping the mixed terms as in Croot, Lev and
Pach~\cite[proof~of~Lemma~1]{clp} gives a dot product in $2n$
coordinates after removing the row and column terms. Ben-Sasson and Ron-Zewi~\cite[Lemma~2.17, ECCC revision~1]{br}
gave the fixed-rate conversion from dispersion to extraction
at linear rank under their exponential approximate duality conjecture.
Alrabiah et al.~\cite[full~version, Theorem~9 and the following
paragraph]{agmr} give the unconditional result and discuss
entropy $O(n/\log n)$ using the tradeoff of Ben-Sasson, Lovett
and Zewi~\cite[Lemma~1.10]{blz}. The latter uses polynomial
Freiman--Ruzsa, proved in characteristic two by Gowers, Green,
Manners and Tao~\cite[Theorem~1.2, arXiv v2]{ggmt}.
Here the loss at bias $2^{-b}$ is $O(\sqrt{nb})$ bits.
For each integer $h\ge0$ we can absorb any table of binary rank at
most $2h$ at a cost of $h$ more bits on each side.

\begin{theorem}\label{thm:bias}
There is an absolute constant $C$ with the following property.
\par\noindent (i) Let $h\ge0$ be an integer, $1\le\ell$, $\ell+h\le k\le n$,
$b\ge1$ and
$Cnb\le(k-h-\ell)^2$. Suppose $f\in\cP_3(n)$ and $f(x+y)$
does not split at level $\ell$. Then
\[
                 \beta_k(f(x+y)+H(x,y)+L(x,y))<2^{-b}
\]
for every table $H$ of binary rank at most $2h$ and every
bilinear form $L$.

\noindent (ii) For all $n,k\ge0$, every $f\in\cP_3(n)$ and every affine map
$T:\V k\to\V n$, the table $f(T(x+y))$ on $\V k\times\V k$
is a table of rank at most $2k$ plus a row and a column function.
\end{theorem}

\begin{proof}
Group the mixed terms according to which side occurs linearly.
Assign the bilinear terms to either group. For some maps
$P,Q:\V n\to\V n$ and functions $r,s$,
\[
   f(x+y)+L(x,y)=r(x)+s(y)+(x,P(x))\cdot(Q(y),y).
\]
Applied to $f\circ T$ in $k$ variables with $L=0$, this proves (ii).

Write $H(x,y)=A(x)\cdot B(y)$ with $2h$ coordinates.
Append $A(x)$ and $B(y)$ to the respective inputs of the dot
product and absorb the separate signs into the weights. These are
still functions of the new inputs since they retain $x$ and $y$.

Suppose the weighted bias is at least $2^{-b}$. Apply
\cite[Theorem~1.2]{duality} to the two inputs in $\V{2n+2h}$,
identified with its dual by the dot product.
The group has exponent two, $2n+2h\le4n$ and $1\le b\le n$ for
$C\ge1$. We get a rectangle of constant dot product and mass at
least $2^{-C_0\sqrt{nb}}$ on each side for an absolute $C_0$.
By the atom bound each inverse image has at least
$2^{k-C_0\sqrt{nb}}\ge2^{\ell+h}$ points for $C\ge C_0^2$.

On the first side fix the first $h$ coordinates of $A$ to their
most frequent joint value. On the second fix the last $h$ of $B$
in the same way. This leaves at least $2^\ell$ points on each side.
Every product in $A\cdot B$ now has a fixed factor, so $H$ is the
sum of a row and a column function. Thus $f(x+y)$ splits, a contradiction.
\end{proof}

\begin{corollary}\label{cor:strong}
Let $\ell,h,k,n,b$ be as in Theorem~\ref{thm:bias}(i), increasing the absolute constant if necessary.
Suppose $F:\V n\to\V m$ has coordinates of degree at most three
and no nonzero parity of $F(x+y)$ splits at level $\ell$.
For independent $X,Y$ of min-entropy at least $k$, put
\[
        Z=F(X+Y)+H(X,Y)+L(X,Y)+r(X)+s(Y),
\]
where each nonzero parity of $H$ has rank at most $2h$,
$L$ is bilinear and $r,s$ are arbitrary maps into $\V m$.
Let $U_m$ be independent and uniform in $\V m$. Then
\[
    \max\{\tv((X,Z),(X,U_m)),\,\tv((Y,Z),(Y,U_m))\}\le (2^m-1)2^{-b-1},
\]
where total variation is half the sum of the absolute differences
of the point masses.
\end{corollary}

\begin{proof}
For a nonzero $\lambda\in\V m$ put
$\beta_\lambda(x)=\E[(-1)^{\lambda\cdot Z}\mid X=x]$.
Choose the weight on $X$ to have the sign of $\beta_\lambda(X)$,
absorbing the two separate phases from $r,s$ into the weights.
Theorem~\ref{thm:bias} gives $\E|\beta_\lambda(X)|<2^{-b}$.
By Fourier inversion,
\[
   \Prob\{Z=z\mid X=x\}-2^{-m}
          =2^{-m}\sum_{\lambda\ne0}(-1)^{\lambda\cdot z}\beta_\lambda(x).
\]
Take absolute values, sum over $z$ and average over $X$.
Half the result is at most $(2^m-1)2^{-b-1}$.
Interchanging the inputs gives the other bound.
\end{proof}

\begin{corollary}\label{cor:extract}
For an absolute constant $C$, let $0\le h<k\le n$, $b\ge1$,
$K=k-h$, $Cnb\le K^2$ and $C(m+t)\le K^3$. Choose $m$ independent
uniform cubics in $\cP_3(n)$ as the coordinates of $F$.
With probability at least $1-2^{-t}$ every nonzero parity of $F$
satisfies the weighted bias conclusion of Theorem~\ref{thm:bias}
for all rank corrections up to $2h$ and all bilinear forms.
On the same event the joint error bounds of
Corollary~\ref{cor:strong} hold for all its perturbations.
\end{corollary}

\begin{proof}
Apply Corollary~\ref{cor:parity} with $g=0$ at $\ell=\lfloor K/2\rfloor$.
By increasing $C$ we have $K\ge2$, $\ell^2\ge C_1n$ and
$\lfloor c_1\ell^3\rfloor\ge m+t$ for the constants of that corollary.
Since $k-h-\ell\ge K/2$, Theorem~\ref{thm:bias} and
Corollary~\ref{cor:strong} apply on the resulting event.
\end{proof}

Here is an explicit choice of exponents. With $K=k-h$,
$0\le h<k\le n$ and $K^2\ge 2Cn$, put
\[
 b=\lfloor K^2/(Cn)\rfloor,\qquad t=\lfloor K^3/C\rfloor .
\]
For $1\le m\le b/2$ the conclusions hold with joint error
at most $2^{-m-1}$. Indeed, take $C$ twice the constant of
the corollary. Then $m\le t$ and $2m\le b$.

For one bit the same failure bound gives, simultaneously
at every rank up to $2h$, the weighted estimate with $g=0$
and the rectangle estimate of Theorem~\ref{thm:grid}, as well
as the sign test in Theorem~\ref{thm:linear}(2). Take the unique nonzero
parity, pad the factors and use uniform laws on the rectangle.
Choosing one weight to be the sign of an arbitrary column
function gives the test. This proves the cubic assertion
in the abstract with $h=\lceil k/2\rceil$. More generally,
if $k/\sqrt n\to\infty$, a rank allowance $(2-\delta)k$
for fixed $0<\delta<2$ still gives exponentially small bias
in $k^2/n$.

Every cubic admits a correction of rank at most $2k$
giving weighted bias one for some two independent sources
of min-entropy $k$, for every $0\le k\le n$.
Take both sources uniform on the same $k$-space.
By Theorem~\ref{thm:bias}(ii) the correction leaves only
row and column terms. Cancel these with separate signs and
extend the rank factors by zero off the space.

At fixed positive entropy
rate, Li~\cite[Theorems~1.6 and~3.22, Lemma~4.11]{li} gives
explicit sumset extractors and a way to reveal a summand with
some entropy loss. For each fixed rate above $1/2$ and each
fixed $\kappa>0$, Li~\cite[Proposition~3.20 and Corollary~3.21]{li}
also obtains exponentially small bias for explicit trace polynomials
against all binary masks of rank at most $\kappa n$, with degree
depending on the rate and $\kappa$. Adding a bilinear form to
a table of rank at most $r$ gives rank at most $r+n$. Append
the $n$ coordinates of one input to one factor and their
coefficients to the other. Thus Li's bound covers both
corrections with $\kappa+1$ in place of $\kappa$.
Our random cubic estimate applies at vanishing rates and charges no
rank for the bilinear term. For quartics the mixed terms can have
degree two on both sides, so the same factorization would use
quadratically many coordinates.

\subsection*{An explicit cubic}
At any fixed entropy rate above one half we can give the cubic explicitly.
What makes the seventh power useful is that every nonzero
derivative has small correlation with every linear phase.
For $\lfloor n/2\rfloor+3\le\ell\le n$, Theorem~\ref{thm:seventh}(1) rules out
splitting below rank $2\ell$. At rank $2\ell$,
Theorem~\ref{thm:bias}(ii) gives a split on a common $\ell$-space.
At $\ell=\lfloor n/2\rfloor+2$, rank $2\ell-2$ already suffices
for every nonzero component when $n\ge7$
(Proposition~\ref{prop:boundary}).
For a deterministic choice, construct a binary irreducible
polynomial of degree $n$ by Shoup's algorithm~\cite[Theorem~3.2]{shoup}
and read one coordinate of the seventh power in the power basis.

\begin{theorem}\label{thm:seventh}
Identify $\V n$ linearly with the field $K$ of order $2^n$.
For any nonzero binary linear form $T$ on $K$, put
$f(x)=T(x^7)$. Then $f\in\cP_3(n)$. Let
$n+5\le 2\ell\le 2n$ and let $H$ be any table of binary
rank less than $2\ell$.
\begin{enumerate}
\item The table $f(x+y)+H(x,y)$ does not split at level $\ell$.
\item For an absolute constant $C$, if $\ell\le k\le n$,
$b\ge1$ and $Cnb\le(k-\ell)^2$, then for every bilinear form $L$,
\[
             \beta_k(f(x+y)+H(x,y)+L(x,y))<2^{-b}.
\]
\end{enumerate}
\end{theorem}

\begin{proof}
Write $T(z)=\operatorname{Tr}(\lambda z)$ with $\lambda\ne0$.
Since $x^7=x\,x^2x^4$ and squaring is binary linear, $f$ has
degree at most three. Let $w\ne0$.
For every binary linear form $a$ we use the derivative bound
from the calculation of Gode and Gangopadhyay~\cite[proof of
Theorem~4, $i=1$]{gode},
\begin{equation}\label{eq:seventh}
 \displayabs{\sum_{x\in K}(-1)^{f(x+w)+f(x)+a(x)}}
 \le M,\qquad M=2^{\lfloor n/2\rfloor+2}.
\end{equation}
We give the calculation since we will need the radical equation again.
The polar form of the quadratic in the exponent, evaluated
at $u,v$, is the trace of $A v^4+Bv^2+Ev$ where
\[
 A=\lambda(wu^2+w^2u),\quad B=\lambda(wu^4+w^4u),\quad
 E=\lambda(w^2u^4+w^4u^2).
\]
Squaring the middle term and taking the fourth power of the
last preserves their traces. Thus $u$ lies in the radical
exactly when $A+B^2+E^4=0$. This polynomial in $u$ has
degree sixteen and leading coefficient $\lambda^4w^8$.
The radical thus has dimension $d\le4$. Squaring the sum
in~\eqref{eq:seventh} and grouping pairs by their difference
leaves only the $2^d$ radical elements, each contributing
at most $2^n$. Since an alternating form has even rank,
$n+d$ is even. This gives~\eqref{eq:seventh}.

As in the proof of Theorem~\ref{thm:bias}, for any bilinear form $L$ write
\[
 f(x+y)+L(x,y)=r(x)+s(y)+\Phi(x)\cdot\Psi(y),
 \qquad \Phi(x)=(x,P(x)),\quad\Psi(y)=(Q(y),y).
\]
Every nonzero linear form on $\Phi(x)$ has sign sum at
most $M$ in modulus. Indeed, a form involving
only $x$ is balanced. Otherwise it is $P(x)\cdot w+a(x)$
with $w\ne0$. Subtracting the columns at $w$ and $0$ reduces
this to~\eqref{eq:seventh} up to an affine term. The same
holds for $\Psi$ by subtracting rows.

We use Li's character argument~\cite[Lemmas~2.13--2.16,
especially (2.4), and Lemma~3.1]{li}, keeping the exact weight
of the zero character. The indicator of an affine $s$-space
in $\V{2n}$ is the average of signed characters from the
annihilator of its direction space. Thus the number of inputs
that $\Phi$ maps into this space is at most
\[
           2^{s-n}+(1-2^{s-2n})M.
\]
For $s<n+\ell$ the first term is at most $2^{\ell-1}$ and
the second is strictly less than $2^{\ell-1}$. Indeed,
$2\ell\ge n+5$ gives $\ell\ge\lfloor n/2\rfloor+3$, so
$M\le2^{\ell-1}$.
Consequently both maps send every set of size at least $2^\ell$
to a set of affine dimension at least $n+\ell$.

If splitting holds on a rectangle, take its bilinear term for
$L$ and append rank factors of $H$ to $\Phi$ and $\Psi$.
Their dot product on the rectangle is a row plus a column.
Taking differences on both sides gives orthogonal direction
spaces. Each has dimension at least $n+\ell$ by projection,
yet their ambient dimension is less than $2n+2\ell$.
This proves (1).

For (2), take any $L$ and apply \cite[Theorem~1.2]{duality}
to the enlarged vectors as in Theorem~\ref{thm:bias}.
Again $1\le b\le n$ and the ambient dimension is at most $4n$.
A weighted bias of at least $2^{-b}$ gives a constant dot
product on sets of mass at least $2^{-C_0\sqrt{nb}}$ each.
Each set therefore contains at least
$2^{k-C_0\sqrt{nb}}\ge2^\ell$ inputs for $C\ge C_0^2$,
contradicting (1).
\end{proof}

\begin{proposition}\label{prop:boundary}
Put $\ell=\lfloor n/2\rfloor+2$.
If $n\ge7$, then for every nonzero binary linear form $T$ on $K$
there is a table $H$ of binary rank at most $2\ell-2$ such that
$T((x+y)^7)+H(x,y)$ splits at level $\ell$.
For every positive multiple of four, including $n=4$, this holds
for a nonzero $T$ satisfying $T(z^2)=T(z)$ for all $z$.
\end{proposition}

\begin{proof}
We seek a direction $w\ne0$ such that $f(x+w)+f(x)$ is affine
on an $\ell$-space $U$ containing $w$.
Mesnager, Kim and Jo~\cite[\S7.2, (35)--(40)]{mkj} relate the radical
to a trace condition for arbitrary coefficients.
For the absolute trace, Gao et al.~\cite[Theorem~6]{gao} give the
distribution of radical dimensions as the direction varies.
We choose one direction for each component.

For the last assertion
take $T$ to be the absolute trace and $w=1$. The radical
equation in the proof of Theorem~\ref{thm:seventh} reduces to
$u^{16}+u=0$, giving the four-dimensional subfield.

For $n\ge7$ write $T(z)=\operatorname{Tr}(\lambda z)$ and let
$E$ be the subfield of order $2^g$, where $g=\gcd(n,2)$.
Choose $v\ne0$ so that
\[
          \alpha E\subseteq\ker\operatorname{Tr},
          \qquad \alpha=\lambda^2v^7.
\]
Indeed, on a basis of $E$ this imposes at most two cubic
equations on the $n$ bits of $v$. The indicator of their
common zeros has binary degree at most six. Each monomial
therefore misses a variable and sums to zero modulo two.
Since zero is a solution, there is another.

Put $w=\lambda^{-1}v^{-3}$, so that $\lambda w^7=\alpha^{-3}$.
Writing $z=t^2+t$, we have
\[
          f(w(t+1))+f(wt)
             =\operatorname{Tr}\big(\alpha^{-3}(z^3+z+1)\big).
\]
The map $t\mapsto z$ has kernel $\F_2$ and image
$\ker\operatorname{Tr}$. Each $z=\alpha a$ with $a\in E$
annihilates the polar form in the $z$ variable. Indeed, for every $y$,
\[
 \operatorname{Tr}\big(\alpha^{-3}(z^2y+zy^2)\big)
   =\operatorname{Tr}\big(a^2y/\alpha+a(y/\alpha)^2\big)=0
\]
since squaring $a^2y/\alpha$ gives $a(y/\alpha)^2$.
As $\alpha E$ lies in the image of $t\mapsto t^2+t$, its
inverse image has dimension $g+1$. This gives $g+1$ radical
directions, including $w$ in the original coordinates.

An alternating form has even rank, so the radical dimension
$d$ has the parity of $n$. Thus $d\ge g+2=2\ell-n$ for $n\ge7$.
The four-dimensional subfield gives the same inequality at $n=4$.
Adjoining one vector from each symplectic pair in the quotient
to the radical gives a totally isotropic space of dimension
$(n+d)/2$. Take an $\ell$-space $U$ in it containing $w$.
The derivative is affine on $U$.

Write $x=c+sw$ with $c$ in a complement of $\F_2w$ in $U$
and $s\in\F_2$. Then
\[
       f(c+sw)=f(c)+s\big(f(c+w)+f(c)\big).
\]
The last term has degree at most two. On taking sums of two
inputs it contributes only a bilinear form and separate terms.
Apply Theorem~\ref{thm:bias}(ii) to $f$ on the complement.
Its rank bound is $2(\ell-1)$. Extend the rank factors and
the bilinear form by composing with a projection onto $U$.
This gives the required splitting on $U\times U$.
\end{proof}

\begin{corollary}\label{cor:seventh}
Let $n+5\le2\ell\le2k\le2n$, $b\ge1$ and $Cnb\le(k-\ell)^2$
for a sufficiently large absolute $C$.
For any surjective binary linear map $T:K\to\V m$ put $F(x)=T(x^7)$.
Form $Z$ as in Corollary~\ref{cor:strong}, allowing each nonzero
parity of $H$ to have binary rank less than $2\ell$.
For every pair of independent sources of min-entropy at least $k$,
\[
    \max\{\tv((X,Z),(X,U_m)),\,\tv((Y,Z),(Y,U_m))\}
                 \le (2^m-1)2^{-b-1}.
\]
\end{corollary}

\begin{proof}
For $0\ne a\in\V m$, surjectivity makes $a\cdot T$ a
nonzero linear form on $K$. Use Theorem~\ref{thm:seventh}(2)
for this form in the Fourier argument of
Corollary~\ref{cor:strong}. No restriction of the sources
to fix rank factors is needed.
\end{proof}

For rank at most $k$ a second argument reaches within
twelve bits of half the dimension. It uses two independent copies
of just one summand and gives explicit constants.

\begin{theorem}\label{thm:collision}
Let $f(x)=T(x^7)$ for any nonzero binary linear form $T$ on $K$.
Let $X,Y$ be independent. Write $c_X=\Pr[X=X']$ and
$c_Y=\Pr[Y=Y']$ for their collision probabilities, using independent copies $X',Y'$.
For any table $H$ of binary rank at most $R$ and any bilinear form $L$,
put $Z=f(X+Y)+H(X,Y)+L(X,Y)$. For all complex weights
$|u|,|v|\le1$,
\[
 \displayabs{\E u(X)v(Y)(-1)^Z}^2
 \le \sqrt{17\cdot2^{n+R}c_Xc_Y^2}+
      \sqrt{2^{\lfloor n/2\rfloor+2}c_X}.
\]
In particular, if both min-entropies are at least $k\ge n/2+12$
and $R\le k$, then
\[
   \max\{\tv((X,Z),(X,U)),\tv((Y,Z),(Y,U))\}<1/10
\]
for an independent uniform bit $U$.
\end{theorem}

\begin{proof}
Use the maps $\Phi,\Psi$ from the proof of Theorem~\ref{thm:seventh}
for this $L$. We need two facts about them. Every nonzero
character on $\Phi$ has sign sum at most $M=2^{\lfloor n/2\rfloor+2}$
in modulus. For $\Psi$ we count representations of a sum.

We claim that
$\Psi(Y)+\Psi(Y')$ has collision probability at most $17c_Y^2$.
Since $\Psi$ retains the input, zero has mass $c_Y$ and
contributes $c_Y^2$.
For a nonzero value, the last block fixes $w=Y+Y'\ne0$.
If $y$ and $z$ both occur as first entries of representations,
\[
             Q(y)+Q(y+w)=Q(z)+Q(z+w).
\]
Sum the four columns of the mixed decomposition at these inputs.
The terms involving $\Phi$ cancel. Thus the difference of
$f(x+w)+f(x)$ in direction $y+z$ is constant in $x$.
For fixed $y$ there are at most sixteen such $z$, by the
polar radical calculation in~\eqref{eq:seventh}. Thus each
nonzero value has at most sixteen ordered representations.
By Cauchy--Schwarz its squared mass is at most sixteen times
the sum of squared pair masses in that fibre. Summing gives at most
$16\sum_{y,z}\Pr[Y=y]^2\Pr[Y'=z]^2=16c_Y^2$.

Write $H(x,y)=A(x)\cdot B(y)$ in $R$ coordinates
and absorb the separate signs into $u,v$. Put
\[
 G(x)=\E_Y v(Y)(-1)^{\Phi(x)\cdot\Psi(Y)+A(x)\cdot B(Y)}.
\]
The squared bias is at most $\E_X|G(X)|^2$. Expand $G(x)^2$
and group the pairs by $a=B(Y)+B(Y')$ before taking absolute
values. Let $p_a$ be the probability of this label and let
$w_a(z)$ be the expectation of $v(Y)v(Y')$ times the indicator
of label $a$ and sum $\Psi(Y)+\Psi(Y')=z$. Then
\[
 G(x)^2=\sum_a(-1)^{A(x)\cdot a}g_a(x),\qquad
 g_a(x)=\sum_z w_a(z)(-1)^{\Phi(x)\cdot z}.
\]
We have $\sum_z|w_a(z)|\le p_a$ and
$\sum_{a,z}|w_a(z)|^2\le17c_Y^2$, since forgetting the
label can only increase the collision probability.
In $\sum_x|g_a(x)|^2$ the diagonal terms give
$2^n\sum_z|w_a(z)|^2$ and the remaining terms contribute
at most $Mp_a^2$ by the character bound.
Since $|G(x)|^2=|G(x)^2|\le\sum_a|g_a(x)|$ and there are at most
$2^R$ labels, Cauchy--Schwarz first in $x$ and then in $a$ gives
\[
\begin{aligned}
 \E_X|G(X)|^2
 &\le \sqrt{c_X}\sum_a\Big(\sum_x|g_a(x)|^2\Big)^{1/2}\\
 &\le \sqrt{c_X}\left(
     \Big(2^{n+R}\sum_{a,z}|w_a(z)|^2\Big)^{1/2}
       +\sqrt M\sum_a p_a\right).
\end{aligned}
\]
Only the first term pays for the number of labels.
This proves the estimate.

For $R\le k$ and $k\ge n/2+12$, take $c_X,c_Y\le2^{-k}$.
The squared bias is at most $\sqrt{17}/4096+1/32<1/25$.
Choose a conditional sign as in Section~\ref{sec:intro}
to bound either joint distance by half the bias bound.
\end{proof}

\begin{proposition}\label{prop:half}
For every even $n=2m>0$ and every nonzero binary linear form $T$
on $K$, there is an $m$-dimensional binary subspace $A$ of $K$
such that $T((x+y)^7)=0$ for all $x,y\in A$.
\end{proposition}

\begin{proof}
For bijective power maps the subfield construction is due to
Braeken, Wolf and Preneel~\cite[Theorem~4 and Corollary~1]{bwp}.
Here it suffices to permute the cosets, which also works when $6\mid n$.
Let $E$ be the subfield of order $2^m$.
The binary linear map taking $b\in K$ to the form
$z\mapsto T(bz)$ on $E$ has a nonzero kernel element $b$,
since the domain has twice the dimension of the codomain.
The quotient $K^\times/E^\times$ has order $2^m+1$,
coprime to seven since the powers of two modulo seven cycle
through $1,2,4$. Thus seventh powering permutes the cosets,
so $bE^\times=a^7E^\times$ for some $a\in K^\times$.
Adjoining zero gives $bE=a^7E$. On $A=aE$ every sum has
its seventh power in $bE$, where $T$ vanishes. Independent
uniform inputs on $A$ therefore give bias one at entropy $n/2$.
\end{proof}

\section{Exact computation by read-once branching programs}\label{sec:programs}

A linear branching program on $\V n$ is a finite directed acyclic
graph with a root. Each internal vertex queries a linear form and
has two outgoing edges, labelled by the possible answers. A sink
returns a bit and may itself be the root. The size $s$ counts
all internal vertices, including unused ones. A topological
ordering shows that every run ends within $s$ steps.

Use the strongly read-once model of Chattopadhyay and
Liao~\cite[Definitions~1 and~2]{cl}. For each internal
vertex $v$ let $U_v$ span all queries on paths from the root to $v$,
and $W_v$ all queries from $v$ to a sink. At a reachable vertex
both spaces include its query and intersect in its span.
Across each edge $uv$ we require $U_u\cap W_v=0$, with $W_v=0$
at a sink and $U_u=0$ at an unreachable vertex. These requirements concern paths in the graph,
whether or not an input follows them. A read-once coordinate
program reads only input bits and repeats none along a path
from the root. The next bit may depend on the answers so far.

The next transfer uses the partition of Chattopadhyay and
Liao~\cite[Lemma~30 and Theorem~8]{cl}. We include the argument
to give the dependence on the size and the one-sided sign test.

\begin{theorem}\label{thm:linear}
Every read-once coordinate program is strongly read-once.
Let $1\le k\le n/2$, let $P$ be a strongly read-once linear
program of size $s$, and take any $f:\V n\to\F_2$.
\begin{enumerate}
\item If $P$ computes $f$ and $f(x+y)$ does not split at
level $k$, then $2s\,2^{2k}>2^n$.
\item Fix an integer $b\ge1$. Suppose that for all independent
$X,Y$, each uniform on a set of size at least $2^k$, and
every $h:\V n\to\F_2$,
\[
        |\E(-1)^{f(X+Y)+h(Y)}|\le2^{-b}.
\]
For uniform $x$ in $\V n$,
\[
     \Prob\{P(x)=f(x)\}\le \tfrac12+2^{-b-1}+s\,2^{2k-n}.
\]
\end{enumerate}
\end{theorem}

\begin{proof}
For coordinate queries the spans intersect precisely in the span
of the common coordinates. Any path to a vertex can be joined
to any path from it, so no common coordinate other than the
current one is possible. The same argument across an edge gives
disjointness.

Assume first that the root is internal. Stop at the edge $uv$
leaving the last vertex on the path with $\dim U_u\le n-k$.
The root satisfies this condition and the spaces grow along
paths. If $v$ is internal, then $\dim U_v>n-k$ and
$\dim(U_v\cap W_v)\le1$, so $\dim W_v\le k$. This holds also
at a sink.

Partition the inputs by this stopping edge, distinguishing the two
answers even when they lead to the same child. There are at most
$2s$ parts. In a part $M$ the forms in $U_u$ determine membership,
since preserving their values repeats the history of a given
input through the labelled edge. The stopping condition depends
only on that edge.
The forms in $W_v$ determine the output on $M$. Extend bases of
the disjoint spaces $U_u,W_v$ to a basis of the dual, with the
first $n-k$ forms containing the former basis and the last $k$
containing the latter. In these coordinates $M=A+B$ with unique
representations, where $A$ is a subset of the first block and $B$
is the entire second block. The output on $x+y$ depends only on
$y\in B$.

If $|M|\ge2^{2k}$ then $|A|,|B|\ge2^k$. Exact computation would
give a splitting on this rectangle. In the absence of a splitting,
all parts have size less than $2^{2k}$, proving the strict size
bound. For agreement, the sign test gives success probability at
most $1/2+2^{-b-1}$ on each large part, since uniform sampling
there is the sum of independent uniform samples. The small parts
together have mass at most $2s\,2^{2k-n}$ and can improve on a fair
guess by at most half their mass.

A root that is a sink computes a constant, whose table splits.
For agreement take both sets to be $\V n$ and $h$ constant.
\end{proof}

In particular, for $1\le k\le n/2$, $Cn\le k^d$ and
$Cq\le k^{d+1}$, the probability that there exists a strong
program with $2s\,2^{2k}\le2^n$ computing a uniform
$f\in\cP_D(n)$ exactly is at most $2^{-q}$. Apply Theorem~\ref{thm:sum}
with zero mask and then Theorem~\ref{thm:linear}(1).
Taking $k=\lceil Cn^{1/d}\rceil$ gives the typical lower
bound $2^{n-O_d(n^{1/d})}$. For the cubic sign test in
part (2) see Corollary~\ref{cor:extract} and its application
with $h=0$. Exponential lower bounds for an
explicit trace cubic were obtained by Gryaznov, Pudl\'ak and
Talebanfard~\cite[Theorem~15 and Corollary~19]{gpt} in their
strong model and by Li and Zhong~\cite[Corollary~4.12]{lz} in
the weak model. Chattopadhyay and Liao~\cite[Theorem~33,
Corollary~35 and Appendix~A]{cl} give the directional bound
in the strong model used here and compare the definitions.

For coordinate programs we can locate the logarithm of the
minimum size to within a bounded additive error. The classical
mixedness criterion~\cite[Definition~7 and Theorem~8]{gpt}
requires distinct assignments outside any fixed suffix of a
given size to leave distinct functions on that suffix.
It will suffice to bound how many assignments share a residual
on a positive fraction of the inputs. The suffix itself may
depend on the input.

\begin{theorem}\label{thm:coordinate}
Put $G=\lfloor(d!\,n)^{1/d}\rfloor$.
For all sufficiently large $n$ every $f\in\cP_D(n)$
has a read-once coordinate program of size at most
$2^{n-G+d+5}$. For the same range of $n$, except with probability
at most $2^{-\lfloor G^2/400\rfloor}$, every such program computing
a uniform $f\in\cP_D(n)$ has size at least $2^{n-G-d-6}$.
\end{theorem}

\begin{proof}
Fixing a prefix leaves the coefficients of degree $D$ on the
unread coordinates unchanged. Thus for a fixed suffix of size $t$
there are at most $2^H$ residual functions, where
\[
           H=\sum_{i=0}^d\binom ti
                 \le\binom{t+d}d\le (t+d)^d/d! .
\]
The first inequality follows by completing each subset to size $d$
using extra coordinates. Take $t=G-d-4$. For large $n$,
$H\le n-2t$, since $G^d-(G-4)^d\ge4d(G-4)^{d-1}$.
Read the prefix in a fixed order, then share one decision tree
for each residual. The size is at most
$2^{n-t}+2^{H+t}\le2^{n-t+1}$.

\proofstep{Coincident residuals}
For the lower bound put
\[
      t=G+d,\qquad p=n-t,\qquad q=\binom td\ge n,\qquad
      h=\lfloor t/100\rfloor .
\]
Indeed $d!\,q\ge(G+1)^d>d!\,n$. We have $8t\le n$ for large $n$.
Write $f_A$ for the coefficient on the subset $A$ of the
coordinates. Fix a suffix $S$ of size $t$. For an assignment $v$
on its complement, the coefficient on $J\subseteq S$ in the
residual is
\[
             c_J(v)=
              \sum_{\substack{R\subseteq S^c\\|J|+|R|\le D}}
                   f_{J\cup R}\prod_{i\in R}v_i .
\]
Two prefixes have the same residual exactly when these
coefficients agree, by uniqueness of the multilinear representative.

For $|J|=d$ the linear parts of $c_J$ give a uniform $q$ by $p$
binary matrix $L_S$. Every difference between prefixes with the
same residual belongs to $K_S=\ker L_S$. The chance that $K_S$
has dimension at least $h$ is at most $2^{hp-hq}$, by counting
ordered independent $h$-tuples it kills. The bound applies to all
suffixes at once at a cost of at most $n^t$, and
$n^t2^{-ht}=o(1)$.

Also, with probability tending to one, in every $S$ each member
occurs in some monomial of degree $D$ supported on $S$ with
coefficient one. Failure costs at most
$n^t t\,2^{-\binom{t-1}d}=o(1)$. Hence every residual on $S$
depends on all its variables, whatever the assigned prefix.

\proofstep{Six independent shifts}
We will need a bound uniform over the assignments made before
the last $8t$ bits. Fix $T\supseteq S$ of size $8t$ and fix six
independent prefix vectors $z_1,\ldots,z_6$. The probability they
all lie in $K_S$ is $2^{-6q}$. Choose $t$ distinct sets $J\subset S$
of size $d-1$, possible since $\binom t{d-1}\ge t$.
For such $J$ the polynomial $c_J$ is quadratic, with polar form
\[
           B_J(z,v)=c_J(v+z)+c_J(v)+c_J(z)+c_J(0).
\]
These forms are independent uniform alternating forms, independent
also of $L_S$. They use the coefficients with exactly $d-1$ suffix
variables and two prefix variables. If all six shifted prefixes
$v+z_i$ give the same residual as $v$, then
\[
              B_J(z_i,v)=c_J(z_i)+c_J(0)
                        \qquad (1\le i\le6)
\]
for every chosen $J$.

Choose six prefix coordinates on which the $z_i$ form an invertible
matrix. Of the $7t$ coordinates in $T\setminus S$ at least $7t-6$
remain outside these six. On any $7t-6$ of them the matrix of the
$6t$ equations is uniform. Indeed for each chosen $J$ and remaining
coordinate $j$, reserve the six coefficients indexed by $J$, $j$
and one of the six pivot coordinates. All these coefficients
are distinct. After fixing the other coefficients, the six entries
$B_J(z_i,e_j)$ are an invertible affine function of the six
reserved bits. This argument concerns only the matrix. The
right sides need not be independent of it.

Rank below $5t$ would give $t$ independent left kernel vectors.
Counting these gives probability at most
$2^{6t^2-(7t-6)t}$. Summing over $S,T$ and the six vectors,
the probability that any such tuple in $K_S$ fails the rank
bound is at most
\[
              n^{9t} 2^{6p-6q} 2^{-t^2+6t}.
\]
The three failure probabilities sum to at most
$3n^{9t}2^{-ht}\le2^{-\lfloor G^2/400\rfloor}$ for large $n$,
since $h=\lfloor t/100\rfloor$ and $\log n=o(t)$.
Thus, simultaneously for all these choices, after any assignment
outside $T$ at most $2^{2t}$ of the $2^{7t}$ assignments on
$T\setminus S$ can give the six collisions.

\proofstep{An adaptive suffix}
Fix a polynomial with the three properties just proved, and any
exact read-once coordinate program. No run can end while at least $t$ bits remain unread. Fix all but
$t$ of those bits. The residual still depends on each of the $t$.
At the cut with $t$ bits unread, all paths of this length arriving
at one vertex have the same unread set $S$. Indeed every bit in
$S$ must be queried on some continuation from that vertex, and
no path into it can have read that bit. Moreover, these paths
give identical residuals, since the continuation uses only $S$.

Give the input the uniform law. Condition on a complete history
up to the point when $8t$ bits remain. Their set $T$ is now fixed
and its bits are still independent and fair. If more than $32$
prefixes have the same residual as the eventual prefix, their
differences from it span dimension at least six. For each candidate
$S\subseteq T$ and each independent six-tuple in $K_S$, the chance
of the six collisions is at most $2^{-5t}$.

Sum over all suffixes \emph{inside $T$}, without conditioning
on the program's eventual choice. The probability is at most
\[
                  \binom{8t}t 2^{6h-5t}<\tfrac12
\]
for large $t$. Indeed $\binom{8t}t 7^{7t}\le8^{8t}$ gives
$\binom{8t}t\le2^{9t/2}$.

At least half the inputs therefore reach cut vertices carrying
at most $32$ prefixes, each with $2^t$ completions. The size is
at least $2^{n-t-6}$, proving the lower bound.
\end{proof}

\section{Approximation by read-once linear branching programs}\label{sec:approx}

In the weakly read-once model of Gryaznov, Pudl\'ak and
Talebanfard~\cite[Definition~1]{gpt}, the query at each reachable vertex $v$
lies outside $U_v^-$, the span of all queries strictly before
$v$ on all paths from the root to $v$, taken together. In particular a final query may combine a new form with earlier
ones. The weak condition and the strong condition of the preceding
section are incomparable on graphs~\cite[Appendix~A]{cl}.

Allow $m$ independent uniform auxiliary bits $R$ in addition
to the uniform input $X\in\V n$. The queries are linear in all
$n+m$ bits. For a program $P$ of size $s$ write
\[
  \rho(f,P)=|\E(-1)^{f(X)+P(X,R)}|,\qquad
  B_{t,k,b}(s)=2^{-b}+2(s+1)2^{k+t-n}.
\]
The advantage in either direction is $\rho/2$. In each
correlation bound the event is simultaneous over all $m,s$
and all programs of the indicated kind.

\begin{theorem}\label{thm:approx}
Let $f$ be uniform in $\cP_D(n)$ and $t\ge1$.
\begin{enumerate}
\item Suppose $2(t+b)\le n$, $Cn\le t^{D-1}$, $Cb\le t$ and
$Cq\le t^D$. With probability at least~$1-2^{-q}$,
\[
       \rho(f+p,P)\le B_{t,t+2b,b}(s)
\]
for every $p\in\cP_{D-1}(n)$ and every strongly read-once $P$.
\item Suppose $D\ge4$, $b\ge1$, $k+t\le n$,
$C2^{2b}n\le t^{D-2}$, $C2^{2b}t\le k$ and
$C2^{2b}q\le k^2t^{D-2}$. With probability at least~$1-2^{-q}$,
\[
       \rho(f,P)\le B_{t,k,b}(s)
\]
for every weakly read-once $P$.
\item For each fixed $b\ge1$ there is a constant $C_{D,b}>0$
such that, for all sufficiently large $n$ and $C_{D,b}t^{D-2}\le n$,
\emph{every} $f\in\cP_D(n)$ has a deterministic weakly read-once
program without auxiliary bits of size at most $2^{n-t}$ and
error at most $2^{-b}$ on uniform inputs.
\end{enumerate}
\end{theorem}

We compare the size needed for small error with the size
below which the error is close to one half. Fix $b\ge2$.
Take $p=D-1$ in the strong model and $p=D-2$ in the weak
model, with $p\ge2$ in either case, and put $T=\lfloor n^{1/p}\rfloor$.
For a constant $A=A_{D,b}$ and all sufficiently large $n$,
except with probability at most $2^{-T^D}$, both statements hold
in the chosen model.
\begin{itemize}
\item Some deterministic program of size at most $2^{n-\lfloor T/A\rfloor}$
has error at most $2^{-b}$.
\item Every program with $s+1\le 2^{n-AT}$ has correlation at
most $2^{-b}$ and hence error at least $(1-2^{-b})/2$,
even with auxiliary inputs.
\end{itemize}
For the first assertion use the coordinate upper bound and
inclusion in the strong model, or part three for the weak model.
For the second use part one with zero perturbation or part two,
replacing $b$ by $b+1$ and taking $q=T^D$. Take $t$ a large
constant times $T+1$, and in part two take $k$ a large constant
times $t$. Increasing $A$ absorbs the term involving $s$.
The mean sign is one minus twice the error.

For any fixed error $\delta\in(0,1/2)$ choose $2^{-b}$ smaller
than both $\delta$ and $1-2\delta$. Thus with probability tending
to one the minimum log sizes at error $\delta$ are
\[
  n-\Theta_{D,\delta}(n^{1/(D-1)})\quad\text{(strong)},\qquad
  n-\Theta_{D,\delta}(n^{1/(D-2)})\quad\text{(weak, $D\ge4$)}.
\]
Part three also gives a linear saving for cubics.
In either correlation bound $B_{t,k,b}(s)\le2^{1-b}$ if
$(s+1)2^{k+t+b+1}\le2^n$. Thus in part one any fixed $C'>2$
gives exponentially small correlation in $t$ for
$s+1\le 2^{n-C't}$ at the first threshold. Take $b$ a
sufficiently small positive fraction of $t$.

\subsection*{One test for both models}

Let $a+t=n$, let $T:\V a\times\V t\to\V n$ be a linear
isomorphism and take a uniform index $i\in\V h$ for any $h$.
Attach to it an affine map $g_i:\V a\to\V t$ and a sign
$\sigma_i\in\{-1,1\}$. Require $g_i(x)$ to be uniform for
each fixed $x$. A Boolean function $f$ passes the
\emph{section test} at $(t,k,b)$ if for every such choice
fewer than $2^k$ rows $x$ have
\[
        |\E_i\,\sigma_i(-1)^{f(T(x,g_i(x)))}|>2^{-b}.
\]
The \emph{parallel test} asks this only when all the linear
parts agree.

\begin{lemma}\label{lem:cut}
Suppose $t,k\ge1$ and $k+t\le n$. Passing the parallel test
implies $\rho(f,P)\le B_{t,k,b}(s)$ for strong programs.
Passing the section test implies the same for weak programs.
\end{lemma}

\begin{proof}
We use the pure-input rank and affine sections of Li and
Zhong~\cite[Lemmas~4.7 and~A.1]{lz}. Their second moment
bound~\cite[Theorem~4.8]{lz} has a collision term even when
the correlation parameter vanishes. We keep the original
edges and resample the past answers by an involution. This will
let us use a test with a small exceptional set even on an edge
of very small probability.

Call a form pure if it ignores the auxiliary bits. The rank
of a query space in this proof is the dimension of its pure
part. Put $a=n-t\ge1$. In the weak model mark a vertex
early if $U_v^-$ has rank $<a$. In the strong model use
$\operatorname{rank}U_v\le a$. The root is early if internal,
sinks are late and earliness is preserved backwards. Partition
inputs by the labelled edge $uv$ crossing this cut. A root
sink gives a single part.

For each part there is a space $A$ of rank $a$ containing
$U_u$ and disjoint from the queries needed for the suffix in
the following sense. In the weak model, $U_u$ has rank at most
$a$, since adjoining one query raises the rank by at most one.
For internal $v$ extend $U_u$ inside $U_v^-$ to rank $a$.
For every full input $i$, let $W(i)$ span the queries along
the path starting at $v$ on $i$. Each new query lies outside
the span of $U_v^-$ and the preceding suffix queries. Hence
$W(i)\cap A=0$. In the strong model take $W(i)=W_v$.
Inside $U_v$ a complement to $U_v\cap W_v$ containing
$U_u$ exists by the edge condition. It has rank at least
$a$ since the intersection has dimension at most one.
Extend $U_u$ to rank $a$ there. At a sink take $W(i)=0$
and extend freely, starting from zero for a root sink.

Let $L$ list the answers to a basis of $A$, starting with
a basis of its pure part. Write $p=\nobreak(x,z)=\nobreak Li$, with $x\in\V a$.
Part membership depends only on $p$. Complete $x$ to linear
coordinates $(x,y)$ on the main input, with inverse $T$.
For uniform $i$, the triple $(x,z,y)$ is uniform since $A$
contains no further independent pure form.

For every suffix space $W$ choose a linear right inverse
$R_W$ of $L$ with image in $W^\perp$, possible by disjointness.
For an arbitrary new answer vector $p$ put
\[
         \Phi_i(p)=i+R_{W(i)}(p-Li).
\]
This input has answers $p$ and the same suffix path, hence
the same $W$ and suffix sign $\sigma_i$. Writing $j=\Phi_i(p)$ and $q=Li$,
we recover $i=j+R_{W(j)}(q-p)$ since $W(j)=W(i)$. Thus
$(i,p)\mapsto(\Phi_i(p),Li)$ is an involution. For fixed
$p$ it takes all $i$ bijectively to the product of the
fiber of $L$ over $p$ and the whole answer space. Consequently
$\Phi_i(p)$ is uniform on that fiber for uniform $i$.

Fix $z$. The $y$-coordinates of $\Phi_i(x,z)$ give affine
maps $g_i(x)$ with uniform values at each $x$, parallel in
the strong case. On answers belonging to the part, the section
score is exactly the conditional correlation before taking
absolute values. Thus the part contributes at most $2^{-b}$
times its probability plus $2^{k-a}$, by first averaging
over $x$ and then over $z$. Sum over at most $2s+1$ parts.
\end{proof}

\subsection*{Parallel sections}

Chattopadhyay and Liao~\cite[Theorem~8]{cl} use a sumset
extractor to bound agreement with strong programs without
auxiliary bits. At fixed error their lower bound on log size
is $n-2k-O(1)$ for entropy $k$ on each side. Theorem~2 of
Alrabiah et al.~\cite{agmr} uses $k$ of order
$n^{1/\lfloor D/2\rfloor}$ for $D\ge4$. The directional
criteria of Gryaznov, Pudl\'ak and Talebanfard~\cite[Theorem~17
and Claim~18]{gpt} and Chattopadhyay and Liao~\cite[Lemma~31
and Theorem~33]{cl} test derivatives on affine spaces.
In the latter bound a test dimension $t$ gives log size at
least $n-t-O(1)$ at fixed error.

Write $\Delta_w f(z)=f(z+w)+f(z)$. Why allow exceptions?
For $C_{D-1}b\le t$, the chance that a fixed direction
outside a fixed $t$-space is bad is at most
$2^{-\Omega_D(t^{D-1})}$ by the list estimate below with
one direction. Listing a basis of the
space alone takes $nt$ bits. These two quantities balance
at $t=n^{1/(D-2)}$. Instead we pay for the space once and
ask for $t$ bad directions independent modulo it.
This changes the balance to $t^D$ against $nt$.

Say that $f$ satisfies the direction bound at $(t,b)$ if
for every $t$-space $U\le\V n$ there is a space $E\supseteq U$
of dimension less than $2t$ such that
\[
 \abs{\E_{y\in U}(-1)^{\Delta_w(f+p)(z+y)}}\le 2^{-b}
 \qquad(w\notin E,\ z\in\V n,\ p\in\cP_{D-1}(n)).
\]

\begin{lemma}\label{lem:directions}
If $1\le t$, $2t\le n$, $Cn\le t^{D-1}$, $Cb\le t$ and
$Cq\le t^D$, a uniform $f\in\cP_D(n)$ satisfies the direction
bound at $(t,b)$ except with probability at most $2^{-q}$.
The following implication holds for every $D\ge1$.
For $1\le t$ and $2t\le n$, the direction bound at
$(t,2b+1)$ implies that $f+p$ passes the parallel test at
$(t,t+2b,b)$ for every $p\in\cP_{D-1}(n)$.
\end{lemma}

\begin{proof}
Here is the bias estimate we need, in the fixed-degree
range of the theorem of Ben-Eliezer, Hod and
Lovett~\cite[original report, Theorem~1]{bhl}. We include a proof
because the same argument with restricted derivatives will
give the direction bound.
For degree bound $j\ge1$ on $N$ bits, the probability that
\emph{some} change of coefficients below degree $j$ gives
absolute bias above $2^{-b}$ is at most $2^{-q}$ if
\[
                        C_j b\le N,\qquad C_j q\le N^j.
\]
Call such a polynomial exceptional. For uniform $f\in\cP_{j+1}(N)$ and
directions $w_i$ independent modulo a fixed subspace $U$, the
restrictions of $\Delta_{w_i}f$ to $U$ are independent and uniform in $\cP_j(U)$.

Indeed take forms $\lambda_i$ vanishing on $U$ and dual
to the directions, and a projection $\pi$ onto $U$.
For arbitrary $g_i\in\cP_j(U)$ the polynomial
\[
             \sum_i\lambda_i(x)g_i(\pi(x-w_i))
\]
realizes these derivatives on $U$. Translating $U$ or
changing terms of degree at most $j$ in the original
polynomial changes only terms below degree $j$ in the
derivatives, since a difference lowers the degree bound by one.

Assume the degree-$j$ bias estimate. For a fixed $t$-space
and list of $h$ directions
independent modulo it, the probability that all $h$ directions
are bad is at most $2^{-hq}$ if $C_j b\le t$ and $C_j q\le t^j$.
Here the polynomial has degree bound $j+1$. A direction is bad
if some translate and some perturbation of degree at most $j$
give derivative bias greater than $2^{-b}$ in absolute value.
Each such derivative requires an exceptional completion, and
the $h$ restrictions are independent.

For $j=1$ a biased form must have zero linear part.
To pass from $j$ to $j+1$, assume $b\ge1$ and put
$h=\lfloor N/(8C_j)\rfloor$, with $C_j\ge1$.
Choose a fixed coordinate block of $2h$ bits and let
$U$ be its coordinate complement. For a completion $F$
of bias greater than $2^{-b}$ in absolute value,
Cauchy--Schwarz gives
\[
 \E_{w}\E_x(-1)^{\Delta_w F(x)}
  =\E_{y\in U}\big(\E_{w}(-1)^{F(y+w)}\big)^2>2^{-2b},
\]
where $w$ ranges over the block. More than a $2^{-2b-1}$
fraction of shifts therefore give bias above $2^{-2b-1}$
on some translate of $U$. For $C_{j+1}$ large enough
$2b+1\le h$, so we can select $h$ independent such shifts.
Each corresponding derivative on $U$ is exceptional at
parameter $2b+1$. Write $N'=N-2h$. We have
$C_j(2b+1)\le N'$ and $\lfloor (N')^j/C_j\rfloor\ge4h$.
The induction bound and the list count give probability at most
\[
  2^{2h^2-h\lfloor(N')^j/C_j\rfloor}
                         \le 2^{-\Omega_j(N^{j+1})}.
\]
The case $b=0$ is empty. This proves the estimate.

Now fix a $t$-space $U$. If the required $E$ does not
exist, we can select $t$ bad directions independent modulo $U$.
The preceding argument with $j=D-1$ bounds the probability,
including the choices of a basis of $U$ and of the directions,
by $2^{2nt-t\lfloor t^{D-1}/C_{D-1}\rfloor}\le2^{-q}$
after increasing $C$.

For the second assertion write $T(x,g_i(x))=R x+Y_i$,
where $Y_i$ is uniform on $U=T(0,\V t)$ and the image of
$R$ complements $U$. Suppose $2^{t+2b}$ rows have large
absolute scores and choose signs to make their scores positive.
Square the average of these signed scores and apply
Cauchy--Schwarz in $i$. The signs $\sigma_i$ cancel.
For each row $x$ at most $2^{t-1}$ rows $x'$ have
$R(x'-x)\in E$ since $\dim(E/U)<t$.
Every other pair contributes at most $2^{-2b-1}$ by the
direction bound. We obtain the contradiction
\[
                 2^{-2b}<2^{t-1}/2^{t+2b}+2^{-2b-1}=2^{-2b}.
\]
\end{proof}

For $b\ge1$ apply Lemma~\ref{lem:directions} at parameter
$2b+1$ and then Lemma~\ref{lem:cut}, increasing $C$ to absorb
the change. For $b=0$ the correlation is at most one.
This proves the first part of Theorem~\ref{thm:approx}.

\subsection*{General sections}
When the linear parts vary, we pay for describing the affine maps
by finding many independent quadratic evaluations on the rows.

\begin{lemma}\label{lem:weak}
Under the hypotheses of part two of Theorem~\ref{thm:approx},
a uniform $f\in\cP_D(n)$ passes the section test at $(t,k,b)$
except with probability at most $2^{-q}$.
\end{lemma}

\begin{proof}
Write $p=D-2$ and $\eta=2^{-b}$. In a failed test there
are $2^k$ rows with absolute score above $\eta$.

\proofstep{Choosing rows}
For $a\le k^p$ and $k$ sufficiently large, any $2^k$ points
of $\V a$ contain a subset $S$ of positive linear rank $r$
such that
\[
                         H_2(S)\gg_p kr .
\]
To prove this put $z=\lfloor k/300\rfloor$. Choose a linear
map $\pi$ to $k$ bits with image on the points of size at
least $2^{k-1}$. Indeed the expected number of ordered
collisions, including equal pairs, is at most $2^{k+1}$,
so Cauchy--Schwarz suffices. Keep a nonzero representative
of each nonzero image. The number of monomials on $k$ bits
of degree at most $3z$ is at most
$7^{3z}(1+1/7)^k\le2^{k/3}$.

The vectors $x\otimes v_{3z}(\pi x)$ are dependent since
$a2^{k/3}<2^{k-1}-1$. On the nonempty support $S$ of a
dependence, writing $m_I$ for a monomial,
\[
          M_I=\sum_{x\in S}m_I(\pi x)x=0\qquad (|I|\le3z).
\]
As $I$ ranges over all subsets, the $M_I$ span $S$ by
point interpolation on $\pi(S)$.

Order subsets by their binary integers and keep a pivot
whenever $M_I$ increases the rank. The family $\mathcal B$
of pivots has size $r$ and all its members have size $>3z$.
For $i\in I\in\mathcal B$, the set $I\setminus\{i\}$ is a
pivot for the moments formed with $v_2(x)$ in place of $x$.
Indeed a linear map takes $v_2(x)$ to $(\pi x)_i x$.
It sends this moment to $M_I$ and each earlier moment to
an earlier one, since setting bit $i$ in an integer below
$I\setminus\{i\}$ gives an integer below $I$.

There are at least $zr/(p+1)$ distinct one-element deletions.
An extension of a deletion is a member obtained by adding one
element. Put $\ell=p+1$. In any nonempty subfamily
some member has at least $z$ deletions with at most $\ell$
extensions in the subfamily. Otherwise start with a member
$E$ and make $\ell$ successive swaps. At each step we have at
least $z$ choices of an original element whose deletion has
more than $\ell$ extensions, since $\ell\le z$. Insert an element
outside $E$, possible since at most $\ell$ original elements
are missing after the deletion. The endpoint determines
the removed elements, so there are at least $z^\ell/\ell!>k^p$
endpoints, impossible. Now remove such a member repeatedly.
Each deletion is charged at most $\ell$ times, proving the
count and hence the assertion on $H_2$.

\proofstep{Choosing columns}
Write $H_2(S)\ge kr/A$ with $A$ depending only on $p$.
Since the points lie in an $r$-space,
$H_2(S)\le 1+r+\binom r2\le2r^2$, so $r\ge k/(2A)$.
Put
\[
       R=\lfloor kr/A\rfloor,\qquad S'=\lfloor t^p/B\rfloor
\]
for a sufficiently large constant $B$ depending only on $p$.
With $M=1024\,\eta^{-2}$, the hypotheses give $a\le n\le k^p$,
$R\ge Mrt$ and $S'\ge Mn$ once $C$ is large enough. Choose
$R$ exceptional rows in $S$ with independent $v_2(x)$ and
orient their scores positively by row signs.

Choose $S'$ indices one at a time. For each row keep the
cell in a new column only if $v_p(g_i(x))$ increases the
rank in that row. Given the preceding choices, the chance
of discarding a uniform index in a fixed row is at most
$\eta/2$. Indeed $g_i(x)$ is uniform and by
Lemma~\ref{lem:rank} fewer than $2^{\lfloor t/2\rfloor}$
points can have evaluation vectors in the preceding span,
whose dimension is at most $S'\le t^p/B$.
Here $C$ ensures $t$ is large and $2b+2\le t$, since
$C2^{2b}n\le t^p$. Giving discarded cells value zero, the
expected signed column sum exceeds $\eta R/2$. Choose an
index attaining at least this expectation. At the end the
retained signed sum exceeds $\eta RS'/2$.

\proofstep{Counting}
For fixed data the retained cells give independent fair
bits under random $f$. Multiply a quadratic isolating the
row by a polynomial of degree at most $p$ isolating the
retained column within that row, and compose with $T^{-1}$.

The points determine the retained cells. At fixed $r$ the number of bits needed is at most
\[
             N=n(r+t)+rR+(r+1)tS'+R+S'.
\]
Indeed specify $T$ on the product of the $r$-space and
$\V t$, the row coordinates, each affine map restricted to
the $r$-space, and the two lists of signs. No index length
enters the count. Since $S'\ge Mn$ and $R\ge Mrt$, each
of $n(r+t),rR,(r+1)tS',R,S'$ is at most $2RS'/M$.
Also $RS'\gg_D k^2t^p$ since $r\gg_D k$. Hence
$64(N+n+q+1)\le\eta^2RS'$ for $C$ sufficiently large.
The independent sign estimate of Section~\ref{sec:cubic}
with $RS'$ as the full cell count gives failure probability
at most $2^{-n-q}$ after summing over the data. Sum over
$1\le r\le n$.
\end{proof}

Combining Lemmas~\ref{lem:cut} and~\ref{lem:weak} proves
the second part of Theorem~\ref{thm:approx}.

\subsection*{Recovering one discarded bit}
The weak model lets us include a linear form in previously
read bits in the last query.

\begin{proof}[Proof of the last part of Theorem~\ref{thm:approx}]
Fix $D,b$ and write $\delta=2^{-b}$. Suppose that after reading $x$ and $y$ we have forgotten
part of $x$, and the remaining task is to return
\[
                          g(w)+L_y(x)
\]
for a known function $g$ and a known linear form $L_y$.
On any affine piece where $g$ is affine and nonconstant,
we can add $L_y$ to the last query on $w$. We arrange that
constant pieces have small total mass, or else find a
different approximation using polynomials of lower degree.

\proofstep{An affine partition}
On $s_0$ bits we need a cost $0\le B(g)\le1$ for each Boolean
function $g$. It must be unchanged by adding a constant.
It should bound the mass of exceptional $w$ where we may
fail to compute $g(w)+L$ in fewer than $2^{s_0}$ queries
counted over the whole tree. Here $L$ is any affine form
and the $w$ coordinates are affine functions of the input.
We require that each change in $w$ be possible while fixing
$L$ and all previous queries. All new queries must remain
weakly read-once. For some $s_0=s_0(D,b)$ we can achieve
\begin{equation}\label{eq:slope}
             \E_{\lambda} B(g+\lambda)\le\delta/4
                        \qquad (g\in\cP_D(s_0)),
\end{equation}
where $\lambda$ is a uniform linear form.

Indeed, in sufficiently many variables every Boolean
function is constant on a flat of any prescribed fixed
dimension. Starting with dimension zero, if $a$ variables
suffice for dimension $m$, use $a+2^a+1$ for dimension
$m+1$. Two parallel $a$-dimensional slices have identical
tables, and corresponding constant $m$-flats extend by
one dimension. For a degree bound $j\ge2$, take the cosets
of the direction of such a constant flat. On each coset the
degree is at most $j-1$, by taking a difference with the
original flat, as in Cohen and Tal~\cite[Claim~3.2 and the proof~of~Theorem~2]{ct}. Choose the dimensions successively so that
after $D-1$ steps the leaves have dimension $b+2$.
To define the cost, use the same sequence of dimensions
for all functions. At each step minimize the mean cost
of the slices over all linear coordinate systems splitting
off the next block. On the final $b+2$ variables assign
cost zero to nonconstant affine functions and one otherwise.
This rule is invariant under adding a constant. Querying each
successive block gives the chosen slices. At a leaf of cost
zero, add $L$ to the final nonzero slope. All these queries
split the current space by the hypothesis on available
changes, so the tree has at most $2^{s_0}$ leaves. Declare
the remaining leaves exceptional. To bound the cost, use the partition
that lowers the degree of $g$ at each step until all leaves
are affine. Adding
$\lambda$ preserves affinity on each leaf and exactly one
of $2^{b+2}$ equally likely slopes makes the result constant.
Minimization can only improve the mean. This proves
\eqref{eq:slope}.

\proofstep{A dichotomy}
Set $\theta=2^{-b-2-2^{s_0}}$ and suppose first that some
$p\in\cP_{D-1}(n)$ has
$|\E(-1)^{f+p}|\ge\theta$. Use the derivative approximation
of Bogdanov and Viola~\cite[Lemma~24, 2007 manuscript]{bv}. For uniform $u$,
the sign of
\[
                \Delta_u f(x)+p(x+u)
\]
has mean $(-1)^{f(x)}\E(-1)^{f+p}$ at every fixed $x$.
Take a majority of $\lceil\delta^{-1}\theta^{-2}\rceil$
independent such signs, reversing the answer if the common
correlation is negative. The variance bound gives error
at most $\delta$ even counting ties as errors. By averaging,
some fixed list works on uniform inputs. Thus a function
of a bounded number of polynomials of degree at most $D-1$
suffices.

Otherwise take an independent uniform origin $a\in\V n$
and uniform linear map $U:\V{s_0}\to\V n$, initially without
a rank condition. Write $g(w)=f(a+Uw)$. Expand $B$ on
the space of truth tables in the characters
\[
                 \chi_I(g)=(-1)^{\sum_{w\in I}g(w)}
                       \qquad (I\subseteq\V{s_0}).
\]
The terms with $\sum_{w\in I}w=0$ sum to the left side
of~\eqref{eq:slope} for this $g$. For any other $I$
choose a coordinate occurring an odd number of times.
With the other columns and $a$ fixed, the exponent as a
function of that column is a sum of an odd number of
translates of $f$ and a constant. It equals $f$ plus a
polynomial of degree at most $D-1$, so the character mean
has modulus below $\theta$. All Fourier coefficients have
modulus at most one. Thus $\E B(g)\le\delta/4+2^{2^{s_0}}\theta
=\delta/2$.

For $n>s_0$ the probability that $U$ has full rank exceeds
$1/2$ by a union bound over nonzero kernel vectors.
Fix a full-rank $U$ with mean cost over origins at most
$\delta$. Choose a linear complement and then a common
origin so that the mean cost over its translates by the
complement is still at most $\delta$. This gives affine
coordinates $(z,w)$ in which the mean of $B(f(z,\cdot))$
over $z$ is at most $\delta$.

\proofstep{Sharing the computation}
Put $p_0=D-2$ and $\ell=t+1$. In the majority case read all
but $\ell$ bits in a tree. For each lower-degree polynomial
record the coefficients through degree $p_0$ in the unread
bits. Terms of higher degree in those bits are fixed.
Merge by the record and read the last $\ell$ bits exactly.

In the other case split $z=(x,y)$ with $|y|=\ell$ and read
$x$ first. Record the residual coefficients in $(y,w)$
through degree $D-2$, and those of degree $D-1$ involving
$w$. Terms of degree $D$ are fixed. The omitted coefficients
of degree $D-1$ in $y$ are affine in $x$. Keep their fixed
parts in the description of the program. After merging by
the record, read $y$. The remaining function is precisely
$g(w)+L_y(x)$ as above. Its cost $B(g)$ is independent
of the omitted bit $L_y(x)$.

Use a minimizing tree for $g$. Changes in $w$ fix $x,y$
and hence $L_y(x)$. On each leaf of cost zero the
final query adds $L_y(x)$ to a linear form whose restriction
to the leaf has nonzero slope. This query is new even
relative to all paths reaching the leaf, since all earlier
queries annihilate the direction space of the leaf in the
$w$ coordinates. On exceptional leaves give an arbitrary
answer. The error is at most the mean cost, hence at most
$\delta$. All queries in affine coordinates are implemented
by linear queries with the known constants absorbed in the
edge labels.

In both cases the first tree has fewer than $2^{n-\ell}$
internal vertices. There are
$O_{D,b}(t^{p_0})$ record bits, since $s_0$ is fixed. Each
record requires fewer than $2^{\ell+s_0}$ further vertices,
since a nonconstant leaf still has a free direction for
the last query. The depth on $w$ is therefore at most $s_0$.
As $\ell=t+1$, the first tree uses at most half the size budget.
Choosing $C_{D,b}$ large enough gives
\[
    2^{n-\ell}+2^{O_{D,b}(t^{p_0})}
       \le 2^{n-t-1}+2^{n-t-1}=2^{n-t}.\qedhere
\]
\end{proof}

\section*{Formal verification}
On 2026-12-17, the deposited package built and replayed with Lean 4.37.1, the independent checker nanoda accepted its roots, and the proofs used only Classical.choice, Quot.sound and propext.
The 63 Lean statements cover all 26 numbered results and 18 further claims.
Lean replayed 176 modules. Of the 67,070 declarations nanoda checked,
2,520 belong to this project.

Lean uses finite inequalities with integer exponents, rank factorizations
and topologically ordered programs. It eliminates coordinates in
Corollary~\ref{cor:section}, counts histories in Lemma~\ref{lem:selection}
and bounds grid deviations of $\eta$ by exponential moments at $\pm\eta/2$.

The cubic estimates via duality use a pinned Lean proof
of~\cite[Theorem~1.2]{duality}. Theorem~\ref{thm:collision} is direct.
Comparator separately checks the theorems against a statement file
whose placeholders the proofs never import. The claim map lists
15 claims supported by citation alone, including the general affine
obstruction and the deterministic choice of field coordinates.

\section*{Availability}
\phantomsection\label{sec:availability}
The archive \texttt{polynomial-sumset-extractors-supplement.zip}
for version \ReleaseVersion{} (\PaperDate,
\href{https://doi.org/\PaperDOI}{doi:\PaperDOI}) contains
the article sources, Lean proofs, claim map, inventory, proof
receipt and instructions for replay and finite checks.

\section*{Use of generative AI}
Generative AI tools assisted with the mathematics, proofs, programs and text.
The author is responsible for all content.

\bibliographystyle{amsplain}
\bibliography{references}
\end{document}